\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref,booktabs,longtable}
\makeatletter
\def\l@subsection{\@tocline{2}{0pt}{2.5pc}{5pc}{}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\extinput}{\textsc{[external topology input]}}
\newcommand{\litmatch}{\textsc{[literature match]}}
\newcommand{\unformalized}{\textsc{\footnotesize [UNFORMALIZED / CONJECTURAL]}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\charpoly}{\operatorname{charpoly}}
\newcommand{\minpoly}{\operatorname{minpoly}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Skew}{\operatorname{Skew}}

\title[Cokernel torsion and the kernel forms of AJ]
{Cokernel torsion and the kernel forms of the AJ conjecture}
\author{Hoang-An Andy Nguyen}
\email{EnDev13.Math@gmail.com}
\urladdr{https://orcid.org/0009-0004-7460-0241}
\thanks{Human contributor. Derivations, Lean~4 formalizations, and manuscript prose were generated by AI systems under the contributor's high-level direction; see Provenance and Disclosure.}

\begin{document}
\begin{abstract}
We give an algebraic framework organizing the kernel forms of the $\mathrm{SL}_2$
AJ conjecture around the $(1+t)$-torsion $\mathcal T_K=(\coker\Theta)[1+t]$ of
boundary evaluation.
An exact sequence reduces exact and radical peripheral AJ to vanishing and
support conditions on $\mathcal T_K$, while after meridian localization
Theorem~U drops classical surjectivity from the divisibility upper bound and a
divided first-order operator supplies curvewise multiplicity lower bounds.
All numbered algebraic theorems and abstract interface wrappers are
kernel-verified in Lean~4.36.0 (Tier~A); instantiating these hypotheses for
actual knots and matching literature conventions remains external (Tier~B:
\extinput{} and \litmatch).
We complement the algebra with computations on $8_{11}$ and other two-bridge
knots and state Conjecture~D1 (Tier~C, \unformalized).
\end{abstract}
\maketitle

\section*{Provenance and Disclosure}
Hoang-An Andy Nguyen served as the human contributor: he initiated the project,
proposed research ideas and scope, steered the AI workflow and verification
standard, and reviewed the high-level framework and selected parts of the
manuscript, without claiming comprehensive manual verification of the proofs,
Lean tactics, computations, or prose.
AI systems carried out the research direction passes, mathematical derivations,
Lean formalizations, computations, reviews, and manuscript drafting: Claude
Opus 5.5 served as primary research and build driver, wrote task briefs, and
conducted audits; Codex gpt-6.2-sol developed Lean proofs, verification tooling,
and computations; and Gemini 4 Neon conducted research direction passes,
adversarial reviews, manuscript drafting, and release/packaging driving.

Each Tier~A statement has a frozen Lean 4.36.0 specification and a promoted
proof. The seven-layer gate checks the lock, source, build, tool hashes,
axioms, SafeVerify replay and imported libraries. SafeVerify replays the
proof in the kernel and matches frozen declarations by kind and elaborated
type, and definitions by body. The axiom set is contained in
\lean{propext}, \lean{Quot.sound} and \lean{Classical.choice}.
The public standalone Lean~4.36.0 formalization packages are archived at
\url{https://github.com/EnDev13/aj-cokernel-torsion-lean} (commit
\lean{3e75f9a}). Table~\ref{tab:lean} in Appendix~\ref{app:ledgers} records
the declarations together with the clean-room Linux Colab public-edition lock
SHA-256 prefixes (\lean{spec}, \lean{lib}, and \lean{olean}).

Every Tier~B external topology input (\extinput), Tier~B literature or
convention match (\litmatch), and Tier~C computation or conjectural claim
(\unformalized) lies outside that certification. A theorem with an interface
hypothesis certifies the implication for any instance of the hypothesis
bundle; verifying that a real knot's skein module is an instance relies on
unformalized topology theorems (\extinput), while verifying that our algebraic
hypotheses, statements, and attributions faithfully match the cited papers and
conventions is an informal reading check (\litmatch). The human contributor
explicitly invites $3$-manifold topology specialists to audit
\lean{ExternalTopologyInterface} and Table~\ref{tab:topology}.

\tableofcontents

\section{Introduction}

\subsection{Motivation}\label{subsec:motivation}
The AJ conjecture of Garoufalidis \cite[Conj.~2 and Prop.~1.5]{gar} relates
the $t=-1$ specialization of a knot's colored Jones recurrence polynomial to
its classical $\mathrm{SL}_2$ boundary character curve. Through the
Frohman--Gelca invariant-torus model \cite[Thms.~1 and 2]{fg} and L\^e's
skein formulation \cite[Lem.~4.4 and Thm.~2]{le}, the comparison passes
through the peripheral ideal $P=\ker\Theta$ of boundary skein evaluation on
the empty skein (knot-theoretic inputs and literature comparisons in this
subsection are Tier~B: \extinput{} and \litmatch).

Recent counterexamples and obstructions show that the gap between quantum
recurrences and classical character curves is governed by cokernel torsion and
higher-order lifting rather than naive specialization (\litmatch):
\begin{itemize}
\item \emph{Exactness fails.} Before meridian localization, exact equality
  $\epsilon(P)=\mathfrak p$ \cite[Conj.~2, \S4.3]{le} fails already for the
  trefoil \cite[Prop.~10 and Cor.~11]{sikora}, motivating Sikora's radical
  form \cite[Conj.~9]{sikora} (proved for torus knots in \cite{tran} and
  refuted in localized recurrence form for marked Whitehead doubles in
  \cite{lls}, with braid-level formalization in \cite{llscheck}). Even after
  meridian localization, Acu\~na \cite[Thms.~2, 13 and \S\S4--5]{acuna}
  disproved the strong AJ conjecture on $8_{11}$: over the boundary curve
  $L+M^6$, the specialized generator carries multiplicity~$2$, between~$1$ in
  the reduced $A$-polynomial \cite{culler,bc} and~$3$ in the Boyer--Zhang
  polynomial $A_{\mathrm{BZ}}$ \cite[\S3.2]{bc}, tracing the failure to
  non-surjectivity of $\Theta$ in \cite[Prop.~6.3]{le}.
\item \emph{Multiplicity bounds need new algebraic targets.} L\^e--Tran's
  divisibility bound \cite[Prop.~3.5, \S\S3.3 and 3.7]{letran} assumes
  surjectivity of the localized classical boundary map $\bar\theta$, which
  fails when multiple sheets cover a boundary curve. On the lower-bound side,
  March\'e's first-order operator $\Upsilon$ \cite[Lems.~2.1--2.2]{marche}
  relies on a peripheral regularity (lifting) hypothesis.
\end{itemize}

This paper isolates the algebraic mechanism behind both phenomena:
Theorems~\ref{thm:dk}--\ref{thm:d1} below (Tier~A, kernel-verified in
Lean~4.36.0) organize the kernel forms of AJ around the $(1+t)$-torsion
$\mathcal T_K=(\coker\Theta)[1+t]$, drop classical surjectivity from the
upper divisibility bound, and construct a lift-invariant divided first-order
operator giving curvewise lower bounds.
Matching a knot's skein module and character ring to these algebraic
hypotheses remains external (Tier~B, Section~\ref{sec:tierb}, \extinput), while
Section~\ref{sec:tierc} records computational evidence on $8_{11}$ and
two-bridge knots together with Conjecture~D1 (Tier~C, \unformalized).

\subsection{Main Results}\label{sec:main}
We state our four main Tier~A theorems here and collect their proofs in
Section~\ref{sec:proofs}.

\paragraph{Conventions and notation.}
For a commutative ring $R$ with a ring automorphism $\tau$, write
$\Skew(R)=R[L^{\pm1};\tau]$ for the skew Laurent ring with commutation rule
$Lr=\tau(r)L$. We send a polynomial $\beta=\sum r_n X^n\in R[X]$ to the
operator $\beta(L)=\sum r_n L^n\in\Skew(R)$.
When $R$ is a DVR, write $K=\Frac(R)$ for its fraction field, $k_R$ for its
residue field, and $\overline V=k_R\otimes_R V$ for the reduction of an
$R$-module $V$.
When $\tau$ induces the identity on $k_R$ ($h_\tau$), coefficient reduction
maps $p\in R[X]$ to $\bar p\in k_R[X]$ and $a\in\Skew(R)$ to
$\bar a\in k_R[L^{\pm1}]$.
A $\Skew(R)$-action on an $R$-module $V$ is \emph{coefficient-compatible}
($h_{\rm coeff}$) if its restriction to $R\subset\Skew(R)$ agrees with the
given $R$-action; under $h_\tau$, left multiplication by $L$ then induces a
$k_R$-linear endomorphism $L_V$ of $\overline V$.
For $x\in V$ and $\beta\in R[X]$, let \lean{GenericKernel} ($h_{\rm kernel}$)
denote the condition that for every $a\in\Skew(R)$, the tensor $1\otimes ax$
vanishes in $K\otimes_R V$ if and only if the image of $a$ in $\Skew(K)$ is a
left multiple of the image of $\beta(L)$, where $\Skew(K)$ uses the unique
extension of $\tau$ to $K$.
All algebraic results in Sections~\ref{sec:main}--\ref{sec:proofs} hold in
arbitrary characteristic.
Throughout the paper, Tier~A marks Lean-verified algebraic theorems, Tier~B
distinguishes unformalized topology inputs (\extinput) from faithfulness
comparisons to published papers (\litmatch), and Tier~C marks unformalized
computations and conjectures (\unformalized).

For our first main theorem, we work before meridian localization. Let $k$ be a
field and $z$ the indeterminate of $k[z]$, interpreted in the skein setting as
$z=1+t$. Let $B$ be a $k[z]$-algebra, $E$ a commutative $k[z]$-algebra and $s$
a commutative $E$-algebra with structure map $\theta\colon E\to s$. Let $S$ be
a left $B$-module, $\Theta\colon B\to S$ a $B$-linear map,
$\epsilon\colon B\to E$ a $k[z]$-algebra map, and $\rho\colon S\to s$ an
$\epsilon$-semilinear map. Define $P=\ker\Theta\subseteq B$, its ideal image
$\epsilon(P)\subseteq E$, the classical kernel $\mathfrak p_s=\ker\theta$ and
its radical $\mathfrak p=\sqrt{\mathfrak p_s}$, the interior torsion
$S[z]=\ker(z\colon S\to S)$, the $(1+t)$-torsion of $\coker\Theta$
\[
  \mathcal T_K=(\coker\Theta)[z]=\ker(z\colon S/\operatorname{im}\Theta\to
  S/\operatorname{im}\Theta),
\]
and the kernel gap $G_K=\mathfrak p_s/(\mathfrak p_s\cap\epsilon(P))$ (which
is $\mathfrak p_s/\epsilon(P)$ once $\epsilon(P)\subseteq\mathfrak p_s$).
Assume the four specialization conditions (note that surjectivity of $\rho$ is
not required):
\begin{align*}
 h_\epsilon&:\ \epsilon\text{ surjective},&
 h_{\epsilon{\rm ker}}&:\ \ker\epsilon=zB,\\
 h_{\rm ker}&:\ \ker\rho=zS,&
 \mathrm{commutes}&:\ \rho(\Theta(b))=\theta(\epsilon(b))
                   \quad\text{for all }b\in B.
\end{align*}

\begin{theorem}[Specialization of the peripheral kernel and AJ criteria;
new]\label{thm:dk}
Under the specialization conditions $h_\epsilon$, $h_{\epsilon{\rm ker}}$,
$h_{\rm ker}$ and $\mathrm{commutes}$ above:
\begin{enumerate}
\item $\epsilon(P)\subseteq\mathfrak p_s$ (which requires only
  $\mathrm{commutes}$). Both $S[z]$ and $\mathcal T_K$ admit $E$-module
  structures restricting along $\epsilon$ to their $B$-module structures, and
  there exist $E$-linear maps $\alpha\colon S[z]\to\mathcal T_K$ and
  $\delta\colon\mathcal T_K\to G_K$ such that $\alpha$ is induced by the
  quotient $S\to\coker\Theta$, $\delta([y])=[\epsilon(b)]$ whenever
  $\Theta(b)=z\cdot y$ (with $[y]\in\mathcal T_K$ and
  $\epsilon(b)\in\mathfrak p_s$), and the sequence
  \[
    S[z]\xrightarrow{\ \alpha\ }\mathcal T_K\xrightarrow{\ \delta\ }G_K
    \longrightarrow 0
  \]
  is exact.
\item Assume in addition hypothesis~\textup{(T)}: $S[z]=0$. Then $\mathcal T_K$
  carries its descended $E$-module structure, and there exist an $E$-linear
  map $d\colon\mathfrak p_s\to\mathcal T_K$ and an $E$-linear isomorphism
  $e\colon\mathcal T_K\xrightarrow{\sim} G_K$ satisfying $e(d(x))=[x]$ for all
  $x\in\mathfrak p_s$ and $d(\epsilon(b))=[y]$ whenever $\Theta(b)=z\cdot y$,
  fitting into a short exact sequence of $E$-modules
  \[
    0\longrightarrow\epsilon(P)\longrightarrow\mathfrak p_s
    \xrightarrow{\ d\ }\mathcal T_K\longrightarrow 0,
  \]
  where the left arrow is the inclusion $\epsilon(P)\hookrightarrow\mathfrak p_s$.
\item Assume in addition hypothesis~\textup{(T)} ($S[z]=0$) and
  hypothesis~\textup{(Red)} ($s$ is reduced, so $\mathfrak p=\mathfrak p_s$).
  Then, in the prime spectrum $\operatorname{Spec}(E)$ with the descended
  $E$-module structure on $\mathcal T_K$,
  \[
    \sqrt{\epsilon(P)}=\mathfrak p
    \iff \operatorname{Supp}_E(\mathcal T_K)\subseteq V(\mathfrak p),
    \qquad
    \epsilon(P)=\mathfrak p
    \iff \mathcal T_K=0.
  \]
\end{enumerate}
\end{theorem}

\noindent\emph{Context.} The exact sequence, criteria, and resulting comparison of AJ kernel
forms (Table~\ref{tab:ajforms}) are new to this work (formalized here); they
place L\^e's Conjecture~2 \cite[Conj.~2, \S4.3]{le}, Sikora's radical ideal
form \cite[Conj.~9]{sikora}, and the peripheral side of Garoufalidis's form
\cite[Conj.~2 and Prop.~1.5]{gar} on a single module $\mathcal T_K$
(\extinput{} for identifying knot skein modules and character rings with this
algebraic setting; \litmatch{} for the cited formulations).

Theorem~\ref{thm:dk} turns every kernel form of the AJ conjecture into a
statement about the single module $\mathcal T_K$ under (T) and (Red);
Section~\ref{sec:derivedkernel} proves Theorem~\ref{thm:dk} (via the general
prime-spectrum criterion Theorem~\ref{thm:idealcrit}) and gives the full
comparison table of AJ forms (Table~\ref{tab:ajforms}).

\begin{theorem}[Theorem U; extending L\^e--Tran {\cite[Prop.~3.5]{letran}}]\label{thm:u}
Let $R$ be a DVR and let $V$ be finite over $R$ with a
coefficient-compatible $\Skew(R)$-action. $V$ may have torsion. Suppose
$\pi\in R$ is irreducible ($h_\pi$), $\tau(\pi)=\pi$ ($h_{\rm fix}$) and
$h_\tau$ holds. Let $x\in V$ and $\beta\in R[X]$ satisfy $h_{\rm kernel}$,
$\beta(0)\ne0$ ($h_{\rm constant}$) and $\bar\beta\ne0$ ($h_{\rm primitive}$).
Then $\beta(0)$ and the leading coefficient of $\beta$ are units,
$\deg\bar\beta=\deg\beta$, and
\[
  \bar\beta\mid\charpoly(L_V).
\]
\end{theorem}

\noindent\emph{Context.} L\^e--Tran \cite[Prop.~3.5, \S\S3.3 and 3.7]{letran} assume finite
generation and surjectivity of the localized classical boundary map (with no
separate torsion-freeness hypothesis) and obtain a divisor of the universal
$\bar B_K$ in the Laurent ring, which agrees up to a unit with the longitude
minimal polynomial and, under surjectivity, with the characteristic polynomial
(\litmatch); here we drop surjectivity, replace the upper
bound by $\charpoly(L_V)$ (allowing torsion in $V$ as in L\^e--Tran), and
record unit endpoint coefficients and degree preservation (formalized here).

Combined with the classical comparison (Theorem~\ref{thm:class}) and
reduced-fibre factorization (Theorem~\ref{thm:reduced}), Theorem~\ref{thm:u}
gives the algebraic sandwich
$\minpoly_{k_R}(\ell)\mid\bar\beta\mid\charpoly(\operatorname{lmul}_\ell)$,
from which Theorem~\ref{thm:factorwise} extracts squarefreeness of
$\minpoly_{k_R}(\ell)$ and exact factorwise multiplicity bounds between $1$
and the total covering degree. Under the Tier~B topology inputs
(Section~\ref{sec:tierb}, \extinput), this specializes to
$A\mid\epsilon(\widehat P)\mid (L-1)A_{\mathrm{BZ}}$ in
$\mathbb C(M)[L^{\pm1}]$, where $A_{\mathrm{BZ}}$ is the Boyer--Zhang
polynomial with restriction-degree multiplicities \cite[\S3.1]{bc}.

For our third main theorem, return to the unlocalized specialization setting
of Theorem~\ref{thm:dk} with $Q=s/\theta(E)$ as an $E$-module, and assume in
addition:
\begin{itemize}
\item $h_s$: $\rho\colon S\to s$ is surjective;
\item $h_F$: $S$ is finite over a commutative Noetherian $k[z]$-algebra $A$
  along a $k[z]$-algebra map $j\colon A\to B$;
\item $h_D$: $Q$ is finite-dimensional over $k$ via $k\to E$;
\item $h_{\rm generic}$: with $G=\Frac(k[[z]])$, the $G$-algebra
  $G\otimes_{k[z]}B$ has no nonzero finite-dimensional modules with
  compatible $G$-action in the universe quantified over by
  \lean{genericModuleVanishing k B}, where $k[z]\to G$ sends $z$ to the
  power-series parameter.
\end{itemize}

\begin{theorem}[Composition factors and radicals; Sikora, Tran, Acu\~na, Li--Li--Sun {\cite{sikora,tran,acuna,lls}}]\label{thm:rad}
Under the hypotheses above, $\mathcal T_K$ and $Q$ admit composition series
whose simple factors agree up to permutation and isomorphism as $B$-modules,
with $Q$ restricted along $\epsilon$. Moreover, $\mathcal T_K$ admits an
$E$-module action restricting to its original $B$-action, and the same
composition-factor comparison holds over $E$. Finally,
\[
  \sqrt{\epsilon(P)}=\sqrt{\mathfrak p_s}
  \qquad\text{in } E,
\]
where $\epsilon(P)$ is the ideal image.
\end{theorem}

\noindent\emph{Context.} Sikora \cite[Conj.~9, Prop.~10 and Cor.~11]{sikora} formulated
unlocalized radical equality $\sqrt{\epsilon(I_K^W)}=A_K$ between the invariant
recurrence ideal and the classical $A$-ideal and proved it for the trefoil,
Tran \cite[Thm.~1 and \S2.3]{tran} proved it for all torus knots using the
clearing identity of \cite[Lem.~2.5]{tran}, Acu\~na \cite[\S4]{acuna} proved
localized weak AJ for $8_{11}$ and located the failed exactness step in
L\^e \cite[Prop.~6.3]{le} via the multiplication-by-$(1+t)$ example, and
Li--Li--Sun \cite[Thm.~1.1, \S8.5 and App.~E]{lls} disproved localized
recurrence radical equality for marked Whitehead doubles of nontrivial torus
knots and addressed invariant recurrence-ideal forms (\litmatch); here we
explain the exactness failure algebraically via the
cokernel-torsion match between $\mathcal T_K$ and $Q$ and deduce unlocalized
peripheral radical equality without assuming $S$ is $z$-torsion-free
(formalized here).

If $s$ is reduced, $\mathfrak p_s$ itself is radical. The theorem works
before meridian localization and permits $z$-torsion in $S$, dispensing with
hypothesis~(T), $S[z]=0$. In a degree-one application, $h_D$ requires
finiteness for the actual classical cokernel. Theorem~\ref{thm:qrel} proves
finite-dimensional module vanishing for any algebra carrying the full quantum
torus relation $LM=qML$ with $q$ not a root of unity; transferring generic
vanishing to the inversion-invariant subalgebra remains an unformalized input
(Tier~C, \unformalized).

For our fourth main theorem, return to the DVR setting with a finite,
torsion-free $R$-module $S$, marked vector $x\in S$, and irreducible
uniformizer $z\in R$ ($h_z$) fixed by $\tau$ ($h_{\rm fix}$), assuming
$h_\tau$ and $h_{\rm coeff}$. Let $U$ be the $R$-span of $\Skew(R)x$ and $H$
its saturation in $S$ (the preimage of the torsion submodule of $S/U$). Write
$\bar L_H$ for residue longitude on $\bar H=k_R\otimes_R H$, and let bars on
vectors denote reduction in the lattice under discussion.
Let $\beta\in R[X]$ satisfy $\beta(0)\ne0$ ($h_{\rm constant}$) and
$h_{\rm kernel}$.
The data \lean{Factors} ($F$) are indexed by a finite decidable set and
consist of pairwise coprime monic irreducibles $A_i\in k_R[X]$, positive
integers $m_i$ with $\bar\beta=\prod_i A_i^{m_i}$, and polynomials $E_i$ with
$E_i\equiv\delta_{ij}\pmod{A_j}$ for all $i,j$.
For $j\ge 0$, let $J_j\subset k_R[X]$ be the ideal spanned by polynomials $p$
admitting $a\in\Skew(R)$ with $\bar a=p(L)$ and $ax=z^js$ for some $s\in S$,
and let $J_{j,i}$ be the image of $J_j$ in $k_R[X]/(A_i^{m_i})$.
Set $Q=\prod_i A_i$. For an operator $Q_{\rm lift}\in\Skew(R)$, an additive
map $N\colon\bar H\to\bar H$ satisfies the \emph{divided rule} $h_N$ if
$Q_{\rm lift}\,a=zb \Longrightarrow N(\bar a)=\bar b$ for all $a,b\in H$.

\begin{theorem}[D1 lower bound and equality criteria; March\'e {\cite[Lems.~2.1--2.2]{marche}}]\label{thm:d1}
In the setting above, suppose $Q=\prod_i A_i$ annihilates longitude on
$\bar S$ ($h_Q$) and the annihilator of $\bar x\in\bar S$ in $k_R[X]$ is
precisely $(Q)$ ($h_{\rm point}$). By Theorem~\ref{thm:divide} below, for any
lift $Q_{\rm lift}\in\Skew(R)$ reducing to $Q(L)$ ($h_{\rm lift}$) there is a
unique additive divided operator $N\colon\bar H\to\bar H$ satisfying $h_N$,
and its cyclic closure is independent of the choice of lift. Take such
$Q_{\rm lift}$ and $N$ with $h_{\rm lift}$ and $h_N$. Each
$b_i=E_i(\bar L_H)\bar x$ belongs to $\ker A_i(\bar L_H)$, and $N$ preserves
that fibre. Let $d_i$ be the dimension over $k_R[X]/(A_i)$ of the smallest
subspace of this fibre containing $b_i$ and stable under $N$, where the field
acts via longitude.
Then $d_i\le m_i$, and these four conditions are equivalent for each $i$:
\begin{enumerate}
\item $d_i=m_i$.
\item For every $j\ge1$, $\dim_{k_R}J_{j,i}=\deg(A_i)\max(m_i-j,0)$
  (\lean{MinimalSmith}).
\item For every $j\ge1$, $J_{j,i}$ is the image of
  $(A_i^{\min(j,m_i)})$ (\lean{MinimalTower}).
\item $J_{j,i}=0$ for $j\ge m_i$, and $J_{m_i-1,i}\ne0$ if $m_i>1$
  (\lean{MinimalLength}).
\end{enumerate}
\end{theorem}

\noindent\emph{Context.} March\'e \cite[Lems.~2.1--2.2]{marche} defines $\Upsilon\colon P\to
S(BM)/P$ as the correction to a first-order peripheral lift under a regularity
hypothesis (\litmatch); here we work with a different
operator $N\colon\bar H\to\bar H$ on the localized saturated cyclic lattice
(identifying the allowed lift corrections $N(1_Y)\bmod F_Y 1_Y$ with
March\'e's regularity setup is Tier~B, \extinput), prove a curvewise lower bound $d_i\le m_i$ on each
supplied multiplicity $m_i$, and establish that equality $d_i=m_i$ is
equivalent to each of three minimal Smith-profile criteria (formalized here).

Under a finite reduced classical fibre identification, Theorems~\ref{thm:factorwise}
and~\ref{thm:resbridge} derive $h_Q$, $h_{\rm point}$ and the existence of an
integral lift $Q_{\rm lift}$ algebraically from Theorem~\ref{thm:u} and the
factorization $F$.

\subsection{Outline}\label{subsec:outline}
Section~\ref{sec:qt} proves the quantum-torus presentation, invariant-torus
basis, coefficient extension, action transport and classical-prime
localization. Section~\ref{sec:lattices} establishes the DVR intertwiner,
recurrence divisibility, classical comparison and reduced-fibre factorization.
Section~\ref{sec:firstorder} constructs the divided first-order operator,
proves lift invariance, and identifies the order-$j$ lifting filtration with
the curve-local ideals and DVR Smith tails. Section~\ref{sec:proofs} proves
Theorems~\ref{thm:dk}, \ref{thm:u}, \ref{thm:rad} and~\ref{thm:d1}, presents
the kernel-form comparison of AJ conjectures (Table~\ref{tab:ajforms}), and
establishes the factorwise bounds, first-order residue bridge and
quantum-relation determinant obstruction
(Theorems~\ref{thm:factorwise}--\ref{thm:qrel}). Section~\ref{sec:tierb}
states the Tier~B topology inputs and conditional geometric consequences
(\extinput). Section~\ref{sec:tierc} presents Conjecture~D1 and the Tier~C
computations on $8_{11}$, $b(75,29)$ and $b(75,59)$ (\unformalized).
Appendix~\ref{app:ledgers} contains the Lean declaration ledger
(Table~\ref{tab:lean}) and the literature input table
(Table~\ref{tab:topology}).

\section{Quantum torus and coefficient extension (Tier A)}\label{sec:qt}

We first record the integral quantum-torus presentation and then establish
the skew Laurent base-change machinery over a general coefficient algebra.

\begin{theorem}[Integral quantum-torus presentation; standard, cf.\ Frohman--Gelca {\cite[Thm.~2]{fg}}]\label{thm:qt}
In the quotient of the free algebra over $\mathbb Z[q^{\pm1}]$ by the
following five relations, the coefficient algebra map is injective:
\[
 LL^{-1}=L^{-1}L=1,\qquad MM^{-1}=M^{-1}M=1,\qquad LM=q^2ML.
\]
The inverse commutation rules are $L^{-1}M=q^{-2}ML^{-1}$ and
$LM^{-1}=q^{-2}M^{-1}L$. For $a,b\in\mathbb N$,
$L^aM^b=q^{2ab}M^bL^a$.
\end{theorem}

\noindent\emph{Context.} Standard (see \cite[Thm.~2]{fg} for the torus skein context, \litmatch); formalized here.

\begin{proof}
The five defining relations hold immediately in the quotient algebra $T_q$.
Rearranging $LM=q^2ML$ gives $ML=q^{-2}LM$; multiplying on the left and right
by $L^{-1}$ yields $L^{-1}M=q^{-2}ML^{-1}$, and multiplying by $M^{-1}$
yields $LM^{-1}=q^{-2}M^{-1}L$.
Induction on $b$ gives $LM^b=q^{2b}M^bL$, and a second induction on $a$ gives
$L^aM^b=q^{2ab}M^bL^a$.

To show that $\mathbb Z[q^{\pm1}]\to T_q$ is injective, let $T_q$ act on the
module of sequences $\mathbb Z\to\mathbb Z[q^{\pm1}]$ by sending $L^{\pm1}$
to the shift $(L^{\pm1}f)(n)=f(n\pm1)$ and $M^{\pm1}$ to weight scaling
$(M^{\pm1}f)(n)=q^{\pm2n}f(n)$. These endomorphisms satisfy all five
relations, so the action factors through $T_q$. Evaluating the image of a
scalar $c\in\mathbb Z[q^{\pm1}]$ on the constant sequence $1$ at $n=0$
recovers $c$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.Common.QuantumTorus.L\_mul\_Linv},
\lean{Linv\_mul\_L}, \lean{M\_mul\_Minv}, \lean{Minv\_mul\_M},
\lean{L\_mul\_M}, \lean{Linv\_mul\_M}, \lean{L\_mul\_Minv},
\lean{L\_pow\_mul\_M\_pow}, \lean{algebraMap\_injective}.}
\end{proof}

For the coefficient-extension results we use a separately defined skew
Laurent algebra $\Skew(R)=R[L^{\pm1};\tau]$. For a commutative ring $C$ and
$q\in C^\times$, put $D=C[M^{\pm1}]$ and take the shift $\tau_D$ fixing $C$
and sending $M$ to $q^2M$. The involution $\sigma$ fixes $C$ and sends
$(M,L)$ to $(M^{-1},L^{-1})$. Write $D^\sigma$ and $T^\sigma$ for the fixed
subrings of $D$ and $\Skew(D)$.

\begin{theorem}[Invariant coefficients and basis; Frohman--Gelca, L\^e--Tran {\cite{fg,letran}}]\label{thm:basis}
The subring $D^\sigma$ consists of polynomials in $M+M^{-1}$ over $C$, and
$D$ is free over $D^\sigma$ on $1,M$. As a left $D^\sigma$-module, $T^\sigma$
is free on $1$ and the elements $L^n+L^{-n}$ and $ML^n+M^{-1}L^{-n}$ for
$n\geq 1$.
\end{theorem}

\noindent\emph{Context.} Standard (see Frohman--Gelca \cite[Thm.~2]{fg} and L\^e--Tran
\cite[\S3]{letran}, \litmatch); formalized here.

\begin{proof}
Let $B\subseteq D^\sigma$ be the $C$-subalgebra generated by $M+M^{-1}$.
Since $M^{-1}=(M+M^{-1})-M$ and $M^2=(M+M^{-1})M-1$, induction on Laurent
exponents shows that $1,M$ span $D$ over $B$ and hence over $D^\sigma$.
If $a+cM=0$ with $a,c\in D^\sigma$, applying $\sigma$ and subtracting gives
$cM=cM^{-1}$; comparing the highest-degree Laurent coefficient of $c$ forces
$c=0$, hence $a=0$. Thus $1,M$ form a basis of $D$ over both $B$ and
$D^\sigma$. Writing any $d\in D^\sigma$ as $a+cM$ with $a,c\in B$ and
applying $\sigma$ again forces $c=0$, so $D^\sigma=B$.

In $\Skew(D)$, an element $\sum_{n\in\mathbb Z}d_nL^n$ is $\sigma$-invariant
if and only if $d_{-n}=\sigma(d_n)$ for every $n$. Hence $d_0\in D^\sigma$,
while for each $n\ge1$ the pair $(d_n,d_{-n})$ is freely determined by
$d_n\in D$ via $d\mapsto dL^n+\sigma(d)L^{-n}$. Expanding each $d_n$ in the
$D^\sigma$-basis $1,M$ of $D$ yields the stated left $D^\sigma$-basis of
$T^\sigma$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.StepZero.mem\_fixedMeridian\_iff},
\lean{meridian\_basis}, \lean{invariantBasis}.}
\end{proof}

\begin{theorem}[Coefficient extension; cf.\ L\^e--Tran {\cite[Lem.~2.1, \S3.4]{letran}}]\label{thm:stepzero}
Let $A$ be a commutative $D$-algebra with a ring automorphism $\tau_A$.
Assume the coefficient map $D\to A$ intertwines $\tau_D$ with $\tau_A$
($h_\tau$), and write $j\colon \Skew(D)\to\Skew(A)$ for the induced map.
If $M^{-1}-M$ maps to a unit in $A$ ($h_{\rm det}$), there is an
$A$-linear isomorphism
\[
 \psi:A\otimes_{D^\sigma}T^\sigma\longrightarrow\Skew(A),
 \qquad \psi(f\otimes b)=f\,j(b).
\]
The rule $(f\otimes a)\cdot b=f\otimes ab$ gives a right $T^\sigma$-action
by $A$-linear maps. Under $\psi$ that action is right multiplication
by $j(b)$.
\end{theorem}

\noindent\emph{Context.} L\^e--Tran prove the classical $\mathbb C(M)$ coefficient isomorphism in
\cite[Lem.~2.1]{letran} and construct the skew DVR version in
\cite[\S3.4]{letran} (\litmatch); here we formulate the
isomorphism for any compatible $D$-algebra in which $M^{-1}-M$ is a unit and
record right $T^\sigma$-equivariance (formalized here).

\begin{proof}
Since $j$ restricts to the given coefficient map on $D^\sigma$, the formula
$f\otimes b\mapsto f\,j(b)$ defines an $A$-linear map $\psi$.
Base-changing the basis of Theorem~\ref{thm:basis} gives an $A$-basis of
$A\otimes_{D^\sigma}T^\sigma$ consisting of $v=1\otimes 1$ and, for each
$n\ge1$, $v_{n,0}=1\otimes(L^n+L^{-n})$ and
$v_{n,1}=1\otimes(ML^n+M^{-1}L^{-n})$.
Write $m,m'\in A$ for the images of $M,M^{-1}$, and let $\delta=(m'-m)^{-1}$
by $h_{\rm det}$. Then $\psi(v)=1$, $\psi(v_{n,0})=L^n+L^{-n}$ and
$\psi(v_{n,1})=mL^n+m'L^{-n}$.
Define an $A$-linear map $G\colon\Skew(A)\to A\otimes_{D^\sigma}T^\sigma$ on
the $A$-basis $\{L^k\}_{k\in\mathbb Z}$ by $G(1)=v$,
$G(L^n)=\delta(m'v_{n,0}-v_{n,1})$ and $G(L^{-n})=\delta(v_{n,1}-mv_{n,0})$
for $n\ge1$. Direct evaluation on basis elements verifies $\psi\circ G=\mathrm{id}$
and $G\circ\psi=\mathrm{id}$.

Right multiplication by $b\in T^\sigma$ is left $D^\sigma$-linear on
$T^\sigma$, so $\mathrm{id}_A\otimes(\cdot b)$ defines a right
$T^\sigma$-action by $A$-linear maps on $A\otimes_{D^\sigma}T^\sigma$. On
pure tensors, $\psi((f\otimes a)\cdot b)=f\,j(ab)=f\,j(a)\,j(b)=\psi(f\otimes a)\,j(b)$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.StepZero.stepZero}.}
\end{proof}

\begin{theorem}[Transport of module actions; standard, cf.\ L\^e--Tran {\cite[\S3]{letran}}]\label{thm:stepone}
Given $h_\tau$, bimodule data as in Theorem~\ref{thm:stepzero}, and a
left $T^\sigma$-module $S$, there is a left $\Skew(A)$-module structure
on $A\otimes_{D^\sigma}S$ satisfying the following rule. Set
$X=A\otimes_{D^\sigma}T^\sigma$ and
$\operatorname{ev}_s(f\otimes a)=f\otimes as$. Then
\[
 y\cdot\operatorname{ev}_s(u\cdot b)=
 \operatorname{ev}_{bs}\bigl(\psi^{-1}(y\psi(u))\bigr)
 \quad (y\in\Skew(A),\ u\in X,\ b\in T^\sigma,\ s\in S).
\]
For a second commutative $D$-algebra $A'$ with compatible shift and
bimodule data, let $f\colon A\to A'$ be a unital ring homomorphism that
preserves the coefficient maps ($h_f$) and intertwines the shifts
($h_{f\tau}$). For any actions on the two
extended modules satisfying the rule, the scalar-change map
$a\otimes s\mapsto f(a)\otimes s$ intertwines their actions via the
induced skew ring map.
\end{theorem}

\noindent\emph{Context.} Standard bimodule base change, applied to the localized setup of
L\^e--Tran \cite[\S3]{letran} (\litmatch); formalized here.

\begin{proof}
For each $y\in\Skew(A)$, set $P_y(u)=\psi^{-1}(y\psi(u))$ on $X$. Because
$\psi$ intertwines right multiplication by $T^\sigma$ with right
multiplication by $j(T^\sigma)$, $P_y$ commutes with the right
$T^\sigma$-action on $X$. Moreover $\operatorname{ev}_s(u\cdot b)=\operatorname{ev}_{bs}(u)$
for all $u\in X$, $b\in T^\sigma$ and $s\in S$.
Define $y\cdot(a\otimes s)=\operatorname{ev}_s(P_y(a\otimes 1))$. For
$r\in D^\sigma$, $(ra)\otimes 1=(a\otimes 1)\cdot r$, so right-action
commutativity and balancing show that the formula is $D^\sigma$-balanced and
descends to an additive endomorphism of $A\otimes_{D^\sigma}S$.
Checking on pure tensors yields $y\cdot\operatorname{ev}_s(u)=\operatorname{ev}_s(P_y(u))$,
from which the module axioms follow directly via $P_1=\mathrm{id}$,
$P_{yz}=P_y\circ P_z$, and additivity in $y$; substituting $u\cdot b$ gives
the displayed rule.

For scalar change along $f\colon A\to A'$, let $g\colon\Skew(A)\to\Skew(A')$
be the induced skew ring map. By $h_f$ and $h_{f\tau}$, $g\circ j_A=j_{A'}$,
so $\psi'\circ(f\otimes\mathrm{id}_{T^\sigma})=g\circ\psi$ and hence
$(f\otimes\mathrm{id}_{T^\sigma})\circ\psi^{-1}=(\psi')^{-1}\circ g$.
Evaluating the transported rule on $a\otimes s=\operatorname{ev}_s(a\otimes 1)$
with $b=1$ gives $(f\otimes\mathrm{id}_S)(y\cdot(a\otimes s))=
g(y)\cdot(f(a)\otimes s)$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.StepZero.stepOne},
\lean{stepOne\_baseChange}.}
\end{proof}

\begin{theorem}[The classical prime; standard, cf.\ L\^e--Tran {\cite[\S3]{letran}}]\label{thm:prime}
Let $k$ be a field, $D=k[t^{\pm1},M^{\pm1}]$ and
$\mathfrak q=\ker(D\xrightarrow{t\mapsto-1} k[M^{\pm1}])$.
Then $\mathfrak q=(1+t)$ and $R=D_{\mathfrak q}$ is a DVR with uniformizer
the image of $1+t$. The image of $M^{-1}-M$ in $R$ is a unit. There is a
residue-field isomorphism with $\Frac(k[M^{\pm1}])$ compatible with the given
specialization on $D$. The shift $M\mapsto t^2M$ extends to $R$, fixes the
uniformizer and induces the identity on the residue field.
\end{theorem}

\noindent\emph{Context.} Standard (the localized coefficient setup of L\^e--Tran
\cite[\S3]{letran}, \litmatch); formalized here.

\begin{proof}
Specialization $t\mapsto -1$ has a section $k[M^{\pm1}]\hookrightarrow D$,
so it is surjective. Modulo $(1+t)$ we have $t=-1$, so every element of $D$
agrees with the image of its specialization; hence $\mathfrak q=(1+t)$.
Since $D$ is a Noetherian domain and $1+t\ne0$ generates the maximal ideal of
the local ring $R=D_{\mathfrak q}$, $R$ is a DVR with irreducible uniformizer
the image of $1+t$. The element $M^{-1}-M$ does not vanish at $t=-1$ (in any
characteristic, its $M^1$-coefficient is $-1\ne0$), so it lies outside
$\mathfrak q$ and becomes a unit in $R$.
The surjection $D\to k[M^{\pm1}]$ gives $D/\mathfrak q\cong k[M^{\pm1}]$,
whose fraction field is $k_R\cong\Frac(k[M^{\pm1}])$.
Because $(-1)^2=1$, the shift $M\mapsto t^2M$ preserves specialization, hence
fixes $\mathfrak q$ setwise and extends to an automorphism of $R$; it fixes
$1+t$ and induces the identity modulo $\mathfrak q$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.StepZero.classicalLocalization}.}
\end{proof}

\section{DVR lattices and classical comparisons (Tier A)}\label{sec:lattices}

We next prove the DVR lattice comparison used in Theorem~\ref{thm:u} and the
three companions that connect Theorem~\ref{thm:u} to recurrences and to a
reduced classical fibre. Throughout this section $R$ is a DVR with residue
field $k_R$ and automorphism $\tau$.

\begin{theorem}[DVR intertwiner; standard]\label{thm:dvr}
Let $\pi$ be irreducible in $R$ ($h_\pi$), with $\tau(\pi)=\pi$
($h_{\tau\pi}$), and assume $h_\tau$. For square $R$-matrices $A,B,C$ on a
common finite index set, if $\det C\ne0$ ($h_C$) and $A\,\tau(C)=CB$ ($h$),
with $\tau$ applied entrywise, then $\charpoly(\bar A)=\charpoly(\bar B)$.
\end{theorem}

\noindent\emph{Context.} Standard DVR lattice argument via Smith normal form, stated here with a
residue-trivial semilinear twist; formalized here.

\begin{proof}
Since $\det C\ne0$ over the DVR $R$, Smith normal form provides invertible
$R$-matrices $P,Q$ and exponents $a_i\in\mathbb N$ such that $CQ=P\Delta$,
where $\Delta=\operatorname{diag}(\pi^{a_i})$.
Set $A'=P^{-1}A\tau(P)$ and $B'=Q^{-1}B\tau(Q)$. Since $\tau(\pi)=\pi$, we
have $\tau(\Delta)=\Delta$, and $A\,\tau(C)=CB$ transforms into
$A'\Delta=\Delta B'$.
Because $\tau$ induces the identity on $k_R$, reducing modulo $\pi$ gives
$\bar A'=\bar P^{-1}\bar A\bar P$ and $\bar B'=\bar Q^{-1}\bar B\bar Q$, so
$\charpoly(\bar A')=\charpoly(\bar A)$ and $\charpoly(\bar B')=\charpoly(\bar B)$.

Entrywise, $A'_{ij}\pi^{a_j}=\pi^{a_i}B'_{ij}$. Whenever $a_j<a_i$,
cancelling $\pi^{a_j}$ yields $\pi\mid A'_{ij}$ (so $\bar A'_{ij}=0$), and
exchanging $(i,j)$ yields $\pi\mid B'_{ji}$ (so $\bar B'_{ji}=0$). Whenever
$a_i=a_j$, cancelling $\pi^{a_j}$ gives $A'_{ij}=B'_{ij}$. Thus $\bar A'$ and
$(\bar B')^{\mathsf T}$ are block triangular with respect to the partition by
$a_i$, with identical diagonal blocks (up to transpose). Taking
characteristic polynomials gives
$\charpoly(\bar A')=\charpoly((\bar B')^{\mathsf T})=\charpoly(\bar B')$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.DVRLattice.charpoly\_eq\_of\_intertwiner}.}
\end{proof}

\begin{theorem}[Recurrence divisibility; L\^e {\cite[Lem.~4.4]{le}}, L\^e--Tran {\cite[Cor.~3.6]{letran}}]\label{thm:rec}
Assume $V$ is finite over $R$, $h_\tau$ and $h_{\rm coeff}$ hold, and
$\bar\beta\mid\charpoly(L_V)$ ($h_\beta$). For $g\in R$ and
$\gamma,\alpha\in\Skew(R)$ suppose $\bar g\ne0$ ($h_g$) and
$g\beta(L)=\gamma\alpha$ ($h_{\rm Le}$). Then $\bar\alpha$ divides
$\charpoly(L_V)$ in $k_R[L^{\pm1}]$.
\end{theorem}

\noindent\emph{Context.} Immediate specialization of L\^e's cleared identity \cite[Lem.~4.4]{le}
(derived from the peripheral-in-recurrence inclusion \cite[Prop.~4.3]{le}), as
used to obtain the recurrence consequence \cite[Cor.~3.6]{letran} of
\cite[Prop.~3.5]{letran} (\litmatch); formalized here.

\begin{proof}
Because $\tau$ induces the identity on $k_R$, coefficient reduction gives a
ring homomorphism $\Skew(R)\to k_R[L^{\pm1}]$ sending $r\mapsto\bar r$ and
$L\mapsto L$. Applying it to $g\beta(L)=\gamma\alpha$ yields
$\bar g\,\bar\beta=\bar\gamma\,\bar\alpha$ in $k_R[L^{\pm1}]$. Since
$\bar g\in k_R^\times$, we obtain $\bar\alpha\mid\bar\beta$, and composing
with $\bar\beta\mid\charpoly(L_V)$ gives $\bar\alpha\mid\charpoly(L_V)$ in
$k_R[L^{\pm1}]$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.TheoremU.recurrence\_dvd\_charpoly}.}
\end{proof}

\begin{theorem}[Classical comparison; L\^e {\cite[\S6.1]{le}}, L\^e--Tran {\cite[Lem.~3.2]{letran}}]\label{thm:class}
Let $A$ be a commutative $k_R$-algebra and assume $h_\tau$ and
$h_{\rm coeff}$. Let $e\colon \overline V\to A$ be a $k_R$-linear
isomorphism carrying $L_V$ to multiplication by $\ell\in A^\times$
($h_L$). If $V$ is finite over $R$ and $A$ finite over $k_R$, then
$\charpoly(L_V)=\charpoly(\operatorname{lmul}_\ell)$.
If $V$ is torsion-free over $R$, $h_{\rm kernel}$ holds and
$e(1\otimes x)=1$ ($h_{\rm point}$), then $\minpoly_{k_R}(\ell)\mid\bar\beta$.
\end{theorem}

\noindent\emph{Context.} Standard linear algebra, formalizing the classical comparison of L\^e
\cite[\S6.1]{le} and L\^e--Tran \cite[Lem.~3.2]{letran} with torsion-freeness
made explicit (\litmatch).

\begin{proof}
The first assertion is conjugation invariance of the characteristic
polynomial under the $k_R$-linear isomorphism $e$.
For the second, $h_{\rm kernel}$ applied to $\beta(L)$ gives
$1\otimes(\beta(L)x)=0$ in $K\otimes_R V$, so $r(\beta(L)x)=0$ for some
nonzero $r\in R$. Because $V$ is torsion-free, $\beta(L)x=0$. Reducing modulo
the maximal ideal and applying $e$ (using $h_L$ and $h_{\rm point}$) gives
$\bar\beta(\ell)=\bar\beta(\ell)\cdot 1=e(\bar\beta(L_V)(1\otimes x))=
e(1\otimes\beta(L)x)=0$, so $\minpoly_{k_R}(\ell)\mid\bar\beta$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.TheoremU.classical\_charpoly\_eq},
\lean{classical\_minpoly\_dvd}.}
\end{proof}

Combining the finite, torsion-free classical comparison with
Theorem~\ref{thm:u} gives the algebraic sandwich on $k_R\otimes_R V$:
\[
 \minpoly_{k_R}(\ell)\mid\bar\beta\mid\charpoly(L_V)
   =\charpoly(\operatorname{lmul}_\ell).
\]

\begin{theorem}[Characteristic polynomial of a reduced fibre; standard]\label{thm:reduced}
Let $F$ be a field, $A$ a reduced finite commutative $F$-algebra and
$\ell\in A^\times$. For each maximal ideal $\mathfrak m$ of $A$ put
$p_{\mathfrak m}=\minpoly_F(\ell\bmod\mathfrak m)$. Then
\[
 \charpoly(\operatorname{lmul}_\ell)=
 \prod_{\mathfrak m}p_{\mathfrak m}^{
        [A/\mathfrak m:F]/\deg p_{\mathfrak m}} .
\]
The product is indexed by maximal ideals, so some $p_{\mathfrak m}$
can coincide.
\end{theorem}

\noindent\emph{Context.} Standard commutative algebra; formalized here.

\begin{proof}
Since $A$ is finite over the field $F$, it is Artinian; being reduced, the
Chinese remainder theorem yields an $F$-algebra isomorphism
$A\cong\prod_{\mathfrak m} A/\mathfrak m$ over its finitely many maximal
ideals. This block-diagonalizes $\operatorname{lmul}_\ell$ into left
multiplication by $\ell_{\mathfrak m}=\ell\bmod\mathfrak m$ on each finite
field extension $E_{\mathfrak m}=A/\mathfrak m$ of $F$.
In the tower $F\subseteq F[\ell_{\mathfrak m}]\subseteq E_{\mathfrak m}$,
multiplication by $\ell_{\mathfrak m}$ on $F[\ell_{\mathfrak m}]$ has
characteristic polynomial $p_{\mathfrak m}$. Choosing an
$F[\ell_{\mathfrak m}]$-basis of $E_{\mathfrak m}$ decomposes
$\operatorname{lmul}_{\ell_{\mathfrak m}}$ into
$[E_{\mathfrak m}:F[\ell_{\mathfrak m}]]=[E_{\mathfrak m}:F]/\deg p_{\mathfrak m}$
identical blocks, giving $\charpoly_F(\operatorname{lmul}_{\ell_{\mathfrak m}})
=p_{\mathfrak m}^{[E_{\mathfrak m}:F]/\deg p_{\mathfrak m}}$. Multiplying
over $\mathfrak m$ completes the proof.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.TheoremU.reduced\_charpoly}.}
\end{proof}

\section{First-order operator and lifting filtration (Tier A)}\label{sec:firstorder}

Return to the DVR setting of Theorem~\ref{thm:d1}: $S$ is a $\Skew(R)$-module
with marked vector $x\in S$, irreducible uniformizer $z\in R$ ($h_z$) fixed
by $\tau$ ($h_{\rm fix}$), $h_\tau$ and $h_{\rm coeff}$. Recall that $U$ is
the $R$-span of $\Skew(R)x$, $H$ is its saturation in $S$, and $\bar L_H$ is
residue longitude on $\bar H=k_R\otimes_R H$.

\begin{theorem}[Division and change of lift; cf.\ March\'e {\cite[Lems.~2.1--2.2]{marche}}]\label{thm:divide}
Assume $S$ is torsion-free over $R$. Let $Q\in k_R[X]$ annihilate
longitude on $\bar S$ ($h_Q$), and let $Q_{\rm lift}\in\Skew(R)$
reduce to $Q(L)$ ($h_{\rm lift}$). There is a unique additive
map $N\colon \bar H\to\bar H$ satisfying the divided rule $h_N$:
\[
 Q_{\rm lift}\,a=zb\quad\Longrightarrow\quad N(\bar a)=\bar b
                   \qquad (a,b\in H).
\]
Separately from $h_Q$, assume $S$ is finite and torsion-free over $R$, let
$Q_{\rm lift}, Q'_{\rm lift}\in\Skew(R)$ share a common reduction in
$k_R[L^{\pm1}]$ ($h_{\rm lift}$), and let additive maps
$N,N'\colon\bar H\to\bar H$ satisfy the divided rules for $Q_{\rm lift}$ and
$Q'_{\rm lift}$ ($h_N$ and $h_{N'}$). Then $N'=N+p(\bar L_H)$ for some
$p\in k_R[X]$, and the smallest $k_R$-subspace containing any given vector and
stable under longitude and the divided operator coincides for $N$ and $N'$.
\end{theorem}

\noindent\emph{Context.} March\'e \cite[Lems.~2.1--2.2]{marche} defines $\Upsilon\colon P\to
S(BM)/P$ as the correction to a first-order peripheral lift under regularity
(\litmatch); here we construct a different operator
$N\colon\bar H\to\bar H$ on the localized saturated cyclic lattice without
that lifting hypothesis (identifying the allowed lift corrections
$N(1_Y)\bmod F_Y 1_Y$ with March\'e's regularity setup is Tier~B, \extinput) and
prove lift invariance of the cyclic closure (formalized here).

\begin{proof}
To see that $H$ is $\Skew(R)$-stable, let $s\in H$ with torsion witness
$r\in R\setminus\{0\}$ satisfying $rs\in U$. For any monomial $cL^n\in\Skew(R)$
($c\in R$, $n\in\mathbb Z$), the commutation rule gives
$\tau^n(r)(cL^n s)=cL^n(rs)\in U$; since $\tau$ is an automorphism,
$\tau^n(r)\ne0$, so $cL^n s\in H$. Extending by additivity from monomials
shows that $H$ is $\Skew(R)$-stable. Because $\tau(z)=z$, multiplication by
$z$ commutes with the skew action.
Saturation of $H$ in $S$ ensures that $\bar H\to\bar S$ is injective: if
$s\in H$ satisfies $s=zc$ in $S$, then $c\in H$. Since $Q(\bar L_S)=0$ and
$Q_{\rm lift}$ reduces to $Q(L)$, for every $a\in H$ the reduction of
$Q_{\rm lift}a$ vanishes in $\bar S$ and hence in $\bar H$, so $Q_{\rm lift}a=zb$
for some $b\in H$. Since $S$ is torsion-free, $b$ is unique; the map
$D\colon H\to H$, $a\mapsto b$, is additive and commutes with $z$-scaling, so
it descends to a unique additive map $N\colon\bar H\to\bar H$ satisfying $h_N$.

For the second assertion, assume $S$ is finite and torsion-free over $R$,
$Q'_{\rm lift}$ and $Q_{\rm lift}$ have the same reduction, and $N,N'$ satisfy
$h_N,h_{N'}$. Then $Q'_{\rm lift}-Q_{\rm lift}=za$ for some $a\in\Skew(R)$.
On the finite-dimensional space $\bar H$, $\bar L_H$ is invertible (with
inverse induced by $L^{-1}$), so Cayley--Hamilton expresses $\bar L_H^{-1}$
as a polynomial in $\bar L_H$; hence the reduced Laurent operator
$\bar a(\bar L_H)$ equals $p(\bar L_H)$ for some $p\in k_R[X]$.
For any $s\in H$, centrality of $z$ gives $Q_{\rm lift}(zs)=z(Q_{\rm lift}s)$,
so applying the divided rule $h_N$ to $(zs, Q_{\rm lift}s)$ yields
$\overline{Q_{\rm lift}s}=N(\overline{zs})=N(0)=0$ in $\bar H$; hence
$Q_{\rm lift}s=zt$ for some $t\in H$. Then $Q'_{\rm lift}s=z(t+as)$,
so $h_{N'}$ and $h_N$ give
$N'(\bar s)=\bar t+\overline{as}=N(\bar s)+p(\bar L_H)\bar s$.
Any $k_R$-subspace stable under $\bar L_H$ is automatically stable under
$p(\bar L_H)$, so stability under $N'$ is equivalent to stability under $N$,
and the two closures coincide.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.D1Core.dividedOperator},
\lean{operator\_lift\_change}.}
\end{proof}

For $j\ge1$ define the order-$j$ lifting filtration
$W_j=z^{j-1}(H/U)[z^j]$. Recall that for every $j\ge0$, $J_j\subset k_R[X]$ is
the ideal spanned by polynomials $p$ admitting $a\in\Skew(R)$ with
$\bar a=p(L)$ and $ax=z^js$ for some $s\in S$ (with $J_0=k_R[X]$). Since $z$
commutes with the skew action and reduction $\Skew(R)\to k_R[L^{\pm1}]$ is
surjective, the set of such polynomials is already an ideal, so membership in
$J_j$ is equivalent to admitting such a lift
(\lean{HQMath.SL2.D1Core.mem\_orderIdeal\_iff}).

Assume now that $S$ is finite and torsion-free over $R$, that $\beta\in R[X]$
satisfies $h_{\rm constant}$ and $h_{\rm kernel}$, and that
\lean{Factors} ($F$) gives $\bar\beta=\prod_i A_i^{m_i}$ with CRT
projectors $E_i$ modulo $Q=\prod_i A_i$ (i.e., $E_i\equiv\delta_{ij}\pmod{A_j}$),
writing $J_{j,i}$ for the image of $J_j$ in $k_R[X]/(A_i^{m_i})$.

\begin{theorem}[Lifting filtration and Smith tails; standard Smith bases, new filtration]\label{thm:smith}
For each $j\ge1$ ($h_j$), $W_j$ admits a $k_R[X]$-module action and a
$k_R[X]$-linear isomorphism to $\prod_i J_{j,i}$. The inverse sends the tuple
represented by $p\in J_j$ to $z^{j-1}[s]$ whenever $a$ reduces to $p(L)$ and
$ax=z^j s$ with $s\in H$. There are bases $(b_{U,r})$ and $(b_{H,r})$ of $U$
and $H$ indexed by the same finite set, with $b_{U,r}=z^{a_r}b_{H,r}$ in $S$
for nonnegative integers $a_r$. For each $j\ge1$,
\[
  \#\{r:a_r\ge j\}=\sum_i\dim_{k_R}J_{j,i}.
\]
\end{theorem}

\noindent\emph{Context.} Existence of aligned Smith bases over a DVR is standard; here we
identify the order-$j$ lifting layers $W_j$ with the product of curve-local
lifting ideals $\prod_i J_{j,i}$ and count the Smith exponent tails by their
dimensions (formalized here).

\begin{proof}
Because $K=\Frac(R)$ is flat over $R$, the inclusion $U\hookrightarrow S$
induces an injection $K\otimes_R U\hookrightarrow K\otimes_R S$, so
$h_{\rm kernel}$ transfers from $S$ to the $\Skew(R)$-stable lattice $U$.
Since $\bar\beta=\prod_i A_i^{m_i}$ is a product of monic polynomials, it is
monic and hence nonzero ($h_{\rm primitive}$). Applying Theorem~\ref{thm:u} to
$U$ therefore gives $\bar\beta\mid\charpoly(\bar L_U)$. By $h_{\rm kernel}$
and torsion-freeness of $S$, $\beta(L)x=0$; because $\bar U$ is spanned by
polynomial evaluations in $\bar L_U$ on $\bar x$ (again expressing
$\bar L_U^{-1}$ as a polynomial in $\bar L_U$), evaluation at $\bar x$ induces
a surjection $k_R[X]/(\bar\beta)\twoheadrightarrow \bar U$. Comparing
dimensions via $\deg\bar\beta\le\deg\charpoly(\bar L_U)=\dim_{k_R}\bar U$
shows this map is an isomorphism
$E\colon k_R[X]/(\bar\beta)\xrightarrow{\sim}\bar U$.

For $j\ge1$, define $f\colon J_j\to W_j$ as follows: given $p\in J_j$, pick
$a\in\Skew(R)$ reducing to $p(L)$ with $ax=z^js$ ($s\in H$ by saturation) and
set $f(p)=z^{j-1}[s]\in H/U$. If a second pair $b\in\Skew(R)$, $t\in H$
satisfies $\bar b=\bar a$ and $bx=z^jt$, then $a-b=zc$ for some
$c\in\Skew(R)$, so $z^j(s-t)=zcx$, giving $z^{j-1}(s-t)=cx\in U$ by
torsion-freeness; thus $f$ is well-defined and additive. Every element of
$W_j$ has the form $z^{j-1}[s]$ with $s\in H$ and $u=z^js\in U$. Choose
$p\in k_R[X]$ with $E(p\bmod\bar\beta)=\bar u\in\bar U$ and pick
$a_0\in\Skew(R)$ reducing to $p(L)$. Then $\overline{a_0x}=\bar u$ in $\bar U$,
so $a_0x-u=zv$ for some $v\in U$; writing $v=bx$ with $b\in\Skew(R)$, the
corrected lift $a=a_0-zb$ still reduces to $p(L)$ and satisfies $ax=u=z^js$,
so $p\in J_j$ and $f(p)=z^{j-1}[s]$. Thus $f$ is surjective.
Moreover, $f(p)=0$ iff $z^{j-1}s\in U$, iff $ax=z(z^{j-1}s)\in zU$, iff
$E(p\bmod\bar\beta)=0$, iff $\bar\beta=\prod_i A_i^{m_i}\mid p$.
By pairwise coprimality of $A_i^{m_i}$, the Chinese remainder map
$g\colon J_j\to\prod_i J_{j,i}$ is surjective with the same kernel
$(\bar\beta)\cap J_j$. Hence $f$ and $g$ induce an additive isomorphism
$W_j\cong\prod_i J_{j,i}$, transporting the $k_R[X]$-module structure onto
$W_j$ with the stated inverse formula.

Since $H$ is finite and torsion-free over the DVR $R$, a single power $z^n$
carries $H$ into $U$, so $U$ and $H$ have equal rank and admit aligned Smith
bases $b_{U,r}=z^{a_r}b_{H,r}$. Under $E$, the image of $J_j$ in
$k_R[X]/(\bar\beta)$ corresponds to $\{\bar u\in\bar U: u\in U\cap z^j H\}$.
Writing $u=\sum_r c_r b_{U,r}=\sum_r c_r z^{a_r}b_{H,r}$, we have
$u\in z^j H$ iff $z^j\mid c_r z^{a_r}$ for every $r$, which forces
$\bar c_r=0$ whenever $a_r<j$ and imposes no restriction on $\bar c_r$ when
$a_r\ge j$. Thus $E(J_j/(\bar\beta))$ has basis $\{\bar b_{U,r}:a_r\ge j\}$,
so its $k_R$-dimension is $\#\{r:a_r\ge j\}$. By the Chinese remainder
isomorphism, that dimension equals $\sum_i\dim_{k_R}J_{j,i}$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.D1Core.mem\_orderIdeal\_iff},
\lean{torsionLayer\_equiv}, \lean{smith\_tails}.}
\end{proof}

\section{Proofs of the main theorems (Tier A)}\label{sec:proofs}

\subsection{Cokernel torsion, exact sequence, and kernel-form comparison}\label{sec:derivedkernel}

We first record the prime-spectrum criterion connecting radical equality of
ideals to the module support of their quotient; it requires no Noetherian
or Nullstellensatz hypothesis.

\begin{theorem}[Prime-spectrum radical criterion; standard]\label{thm:idealcrit}
Let $E$ be a commutative ring and let $I\subseteq J$ be ideals of $E$ with $J$
radical ($\sqrt J=J$). Then, in $\operatorname{Spec}(E)$,
\[
  \sqrt I=J \iff \operatorname{Supp}_E(J/I)\subseteq V(J),
\]
where $\operatorname{Supp}_E(M)=\{\mathfrak q\in\operatorname{Spec}(E) :
M_{\mathfrak q}\ne 0\}$ and $V(J)=\{\mathfrak q\in\operatorname{Spec}(E) :
J\subseteq\mathfrak q\}$.
\end{theorem}

\noindent\emph{Context.} Standard commutative algebra over the full prime spectrum; formalized
here.

\begin{proof}
Recall that for an $E$-module $M$ and $\mathfrak q\in\operatorname{Spec}(E)$,
we have $\mathfrak q\in\operatorname{Supp}_E(M)$ if and only if there exists
$m\in M$ with $\operatorname{Ann}_E(m)\subseteq\mathfrak q$.

Suppose first that $\sqrt I=J$, and let
$\mathfrak q\in\operatorname{Supp}_E(J/I)$. Pick a class $[x]\in J/I$
($x\in J$) with $\operatorname{Ann}_E([x])\subseteq\mathfrak q$. Every
$a\in I$ satisfies $ax\in I$, so $a\in\operatorname{Ann}_E([x])\subseteq
\mathfrak q$. Thus $I\subseteq\mathfrak q$, giving
$\mathfrak q\in V(I)=V(\sqrt I)=V(J)$.

Conversely, assume $\operatorname{Supp}_E(J/I)\subseteq V(J)$. Since
$I\subseteq J$ and $J$ is radical, we have $\sqrt I\subseteq J$. To prove
$J\subseteq\sqrt I$, it suffices to show $V(I)\subseteq V(J)$. Let
$\mathfrak q\in V(I)$, so $I\subseteq\mathfrak q$, and suppose for
contradiction that $J\not\subseteq\mathfrak q$. Choose $x\in J\setminus
\mathfrak q$. For any $a\in\operatorname{Ann}_E([x])$, we have
$ax\in I\subseteq\mathfrak q$; since $\mathfrak q$ is prime and
$x\notin\mathfrak q$, this forces $a\in\mathfrak q$. Hence
$\operatorname{Ann}_E([x])\subseteq\mathfrak q$, which places $\mathfrak q$ in
$\operatorname{Supp}_E(J/I)\subseteq V(J)$, contradicting
$J\not\subseteq\mathfrak q$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.DerivedKernel.ideal\_criteria}.}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dk}]
Write $C=\coker\Theta=S/\operatorname{im}\Theta$, let $q\colon S\to C$ be the
quotient map, and write $I=\epsilon(P)\subseteq E$ and
$J=\mathfrak p_s=\ker\theta\subseteq E$.

\emph{Part (1).}
If $b\in P=\ker\Theta$, then $\mathrm{commutes}$ gives
$\theta(\epsilon(b))=\rho(\Theta(b))=\rho(0)=0$, so $\epsilon(b)\in J$;
hence the ideal image $I=\epsilon(P)$ satisfies $I\subseteq J$.
For any $B$-module $M$, every element of $\ker\epsilon=zB$
($h_{\epsilon{\rm ker}}$) has the form $za=az$ (by centrality of $z$), which
annihilates $M[z]=\ker(z\colon M\to M)$. Because $\epsilon\colon B\to E$ is
surjective ($h_\epsilon$), the $B$-actions on $S[z]$ and
$\mathcal T_K=C[z]$ descend to $E$-module structures restricting along
$\epsilon$ to their original $B$-module structures.

Since $q\colon S\to C$ is $B$-linear, it sends $S[z]$ into $C[z]=\mathcal T_K$,
and by surjectivity of $\epsilon$ the resulting map
$\alpha\colon S[z]\to\mathcal T_K$ is $E$-linear with $\alpha(y)=q(y)$.
To construct $\delta\colon\mathcal T_K\to G_K=J/I$, take any
$t\in\mathcal T_K$ and lift $t=q(y)$ for some $y\in S$. Then
$q(z\cdot y)=z\cdot q(y)=0$, so $\Theta(b)=z\cdot y$ for some $b\in B$.
Applying $\mathrm{commutes}$ and $h_{\rm ker}$ ($\ker\rho=zS$) gives
$\theta(\epsilon(b))=\rho(\Theta(b))=\rho(z\cdot y)=0$, so
$\epsilon(b)\in J$. If also $q(y')=q(y)$ and $\Theta(b')=z\cdot y'$, then
$y-y'=\Theta(a)$ for some $a\in B$, whence
$\Theta(b-b'-za)=z\cdot y-z\cdot y'-z\cdot\Theta(a)=0$ and
$b-b'-za\in P$. Applying $\epsilon$ kills $za\in\ker\epsilon$, yielding
$\epsilon(b)-\epsilon(b')\in I$ and therefore $[\epsilon(b)]=[\epsilon(b')]$
in $G_K=J/I$. Hence $\delta([y])=[\epsilon(b)]$ is well defined. Additivity
follows from $\Theta(b+b')=z\cdot(y+y')$, and for $e=\epsilon(a)\in E$ the
relation $\Theta(ab)=z\cdot(a\cdot y)$ gives
$\delta(e\cdot[y])=[\epsilon(ab)]=e\cdot\delta([y])$, so $\delta$ is
$E$-linear.

For exactness at $\mathcal T_K$, if $y\in S[z]$ then $\Theta(0)=0=z\cdot y$, so
$\delta(\alpha(y))=[\epsilon(0)]=0$. Conversely, suppose $\delta(t)=0$ for
$t=q(y)$ with $\Theta(b)=z\cdot y$. Then $\epsilon(b)\in I=\epsilon(P)$. By
surjectivity of $\epsilon$, there exists $c\in P$ with $\epsilon(c)=\epsilon(b)$,
so $b-c\in\ker\epsilon=zB$; write $b-c=za$. Then
$z\cdot\Theta(a)=\Theta(za)=\Theta(b-c)=\Theta(b)=z\cdot y$, so
$y-\Theta(a)\in S[z]$ and $\alpha(y-\Theta(a))=q(y-\Theta(a))=q(y)=t$. Thus
$\ker\delta=\operatorname{im}\alpha$. For surjectivity of $\delta$, given any
$x\in J$ lift $x=\epsilon(b)$ via $h_\epsilon$; then
$\rho(\Theta(b))=\theta(\epsilon(b))=\theta(x)=0$, so
$\Theta(b)\in\ker\rho=zS$. Writing $\Theta(b)=z\cdot y$ gives
$q(y)\in\mathcal T_K$ and $\delta(q(y))=[\epsilon(b)]=[x]$.

\emph{Part (2).}
Assume hypothesis~(T), $S[z]=0$. By exactness at $\mathcal T_K$,
$\ker\delta=\operatorname{im}\alpha=0$, so $\delta$ is bijective and defines
an $E$-linear isomorphism $e\colon\mathcal T_K\xrightarrow{\sim} G_K$. Let
$\pi\colon J\twoheadrightarrow G_K$ be the quotient map and set
$d=e^{-1}\circ\pi\colon J\to\mathcal T_K$. Then $e(d(x))=[x]$ for all
$x\in J$; whenever $\Theta(b)=z\cdot y$, we have
$e(d(\epsilon(b)))=[\epsilon(b)]=\delta([y])=e([y])$, so $d(\epsilon(b))=[y]$
by injectivity of $e$. The inclusion $I\hookrightarrow J$ is injective, $d$ is
surjective because $\pi$ and $e^{-1}$ are, and $\ker d=\ker\pi=I$, giving the
short exact sequence $0\to I\to J\xrightarrow{d}\mathcal T_K\to 0$.

\emph{Part (3).}
Assume hypotheses~(T) and~(Red) ($s$ is reduced). If $x\in\sqrt J$, then
$\theta(x)^n=\theta(x^n)=0$ for some $n$, whence $\theta(x)=0$ by reducedness
of $s$; thus $J$ is radical and $\mathfrak p=\sqrt J=J$. Because
$e\colon\mathcal T_K\xrightarrow{\sim} J/I$ is an $E$-linear isomorphism,
$\operatorname{Supp}_E(\mathcal T_K)=\operatorname{Supp}_E(J/I)$, so
Theorem~\ref{thm:idealcrit} yields
$\sqrt I=\mathfrak p\iff\operatorname{Supp}_E(\mathcal T_K)\subseteq
V(\mathfrak p)$. Finally, $I=\mathfrak p=J$ holds if and only if $J/I=0$,
which via the isomorphism $e$ holds if and only if $\mathcal T_K=0$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.DerivedKernel.specialized\_le},
\lean{kernel\_sequence},\\ \lean{short\_exact}, \lean{kernel\_criteria}.}
\end{proof}

\paragraph{Comparison of kernel forms of the AJ conjecture.}
Table~\ref{tab:ajforms} organizes the kernel formulations of the AJ conjecture
around the single module $\mathcal T_K=(\coker\Theta)[z]$. The standing
algebraic hypotheses for the Tier~A equivalences in the table are the
specialization conditions $h_\epsilon$, $h_{\epsilon{\rm ker}}$, $h_{\rm ker}$
and $\mathrm{commutes}$ together with hypothesis~(T) ($S[z]=0$) and
hypothesis~(Red) ($s$ reduced), so that $G_K\cong\mathcal T_K$ and
$\mathfrak p_s=\mathfrak p$. Without~(Red), $\mathcal T_K=0$ characterizes
$\epsilon(P)=\mathfrak p_s$ rather than $\epsilon(P)=\mathfrak p$; without~(T),
the kernel gap is the quotient $G_K\cong\mathcal T_K/\operatorname{im}(S[z])$
rather than $\mathcal T_K$ itself. After meridian localization, write $\tilde t$
for the meridian-localized classical boundary ring (identifying with
$\mathbb C(M)[L^{\pm1}]$ in the two-bridge comparison),
$\bar{\mathfrak p}=\tilde t\,\mathfrak p$ for the localized classical kernel,
and $\overline{\mathcal T}_K$ for the meridian-localized $(1+t)$-torsion.
Identifying $(B,E,S,s,\Theta,\theta)$ with a knot's skein modules and character
rings, and passing from localized ideal equalities in $\tilde t$ to polynomial
identifications for $\epsilon(\widehat P)$ and $A$ via flat meridian base
change, are external topology inputs (\extinput); the reported outcomes on $3_1$,
$4_1$ and $8_{11}$ from our calculations are unformalized computations (Tier~C,
\unformalized).

\begingroup
\footnotesize
\renewcommand{\arraystretch}{0.92}
\begin{longtable}{@{}p{.24\textwidth}p{.27\textwidth}p{.43\textwidth}@{}}
\multicolumn{3}{@{}p{.98\textwidth}@{}}{%
\label{tab:ajforms}%
\textbf{Table~\thetable.} Kernel forms of the AJ conjecture in terms of
$\mathcal T_K=(\coker\Theta)[z]$ (new comparison table). Standing hypotheses
for the Tier~A equivalences: $h_\epsilon$, $h_{\epsilon{\rm ker}}$,
$h_{\rm ker}$, $\mathrm{commutes}$, (T) ($S[z]=0$) and (Red) ($s$ reduced).
Here $\tilde t$, $\bar{\mathfrak p}=\tilde t\,\mathfrak p$ and
$\overline{\mathcal T}_K$ denote the meridian-localized classical boundary
ring, classical kernel and $(1+t)$-torsion.}\\[4pt]
\toprule
\raggedright Form and usual statement &
\raggedright Condition on $\mathcal T_K$ (or $z$-power torsion) &
\raggedright Scope and knot status\tabularnewline
\midrule
\endfirsthead
\multicolumn{3}{@{}l@{}}{\textbf{Table~\thetable{} (continued).}}\\[2pt]
\toprule
\raggedright Form and usual statement &
\raggedright Condition on $\mathcal T_K$ (or $z$-power torsion) &
\raggedright Scope and knot status\tabularnewline
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
\raggedright Exact peripheral (L\^e \cite[Conj.~2, \S4.3]{le}):
$\epsilon(P)=\mathfrak p$ &
\raggedright $\mathcal T_K=0$ &
\raggedright Equivalence Tier~A under (T)+(Red) (Thm.~\ref{thm:dk}); knot
match \extinput. Exact equality fails on $3_1$ (Sikora
\cite[Prop.~10, Cor.~11]{sikora}, \litmatch); our unlocalized Tier~C computations
give length~$1$ on $3_1$, length~$5$ on $4_1$, and on $8_{11}$ nonzero generic
support plus $72$ isolated length-$1$ points with seven unresolved exceptional
traces (\unformalized).\tabularnewline
\addlinespace[3pt]
\raggedright Unlocalized radical:
$\sqrt{\epsilon(P)}=\mathfrak p$ &
\raggedright $\operatorname{Supp}_E(\mathcal T_K)\subseteq V(\mathfrak p)$ &
\raggedright Equivalence Tier~A under (T)+(Red) (Thm.~\ref{thm:dk}); holds
without (T) under $h_s,h_F,h_D,h_{\rm generic}$ (Thm.~\ref{thm:rad}, Tier~A);
knot match \extinput. Unlocalized Tier~C computations confirm
$\operatorname{Supp}_E(\mathcal T_K)\subseteq V(\mathfrak p)$ on $3_1$
(length~$1$) and $4_1$ (length~$5$), and verify $72$ isolated length-$1$ points
on $V(\mathfrak p)$ for $8_{11}$ with seven exceptional traces unresolved
(\unformalized).\tabularnewline
\addlinespace[3pt]
\raggedright Localized exact:
$\tilde t\,\epsilon(P)=\tilde t\,\mathfrak p$ (generator match
$\epsilon(\widehat P)\asymp A$, \extinput) &
\raggedright $\overline{\mathcal T}_K=0$ ($\mathcal T_K$ vanishes after
meridian localization) &
\raggedright Equivalence Tier~A via Thm.~\ref{thm:dk} on the localized
specialization under localized (T)+(Red); flat base change and generator
identification \extinput. Holds on $3_1,4_1$ (\litmatch/\unformalized); fails on
$8_{11}$ (\cite[\S4]{acuna}, \litmatch; exponent~$2$ vs~$1$,
\unformalized).\tabularnewline
\addlinespace[3pt]
\raggedright Localized radical:
$\sqrt{\tilde t\,\epsilon(P)}=\tilde t\,\mathfrak p$ (generator match
$\operatorname{rad}(\epsilon(\widehat P))\asymp A$, \extinput) &
\raggedright $\operatorname{Supp}_{\tilde t}(\overline{\mathcal T}_K)\subseteq
V(\bar{\mathfrak p})$ &
\raggedright Equivalence Tier~A via localized Thm.~\ref{thm:dk} under
localized (T)+(Red); factor match $p\mid\bar\beta\iff
p\mid\minpoly_{k_R}(\ell)$ Tier~A (Thm.~\ref{thm:factorwise}); flat base change
and generator identification \extinput. Holds on $3_1,4_1,8_{11}$
(\litmatch/\unformalized).\tabularnewline
\addlinespace[3pt]
\raggedright Sikora's radical \cite[Conj.~9]{sikora}:
$\sqrt{\epsilon(I^\sigma)}=\mathfrak p$ ($I^\sigma\leftrightarrow I_K^W$) &
\raggedright $\operatorname{Supp}_E(\mathfrak p/\epsilon(I^\sigma))\subseteq
V(\mathfrak p)$; implied by $\operatorname{Supp}_E(\mathcal T_K)\subseteq
V(\mathfrak p)$ if $P\subseteq I^\sigma$ and $\epsilon(I^\sigma)\subseteq
\mathfrak p$ &
\raggedright Inclusions $P\subseteq I^\sigma$ and
$\epsilon(I^\sigma)\subseteq\mathfrak p$ are separate inputs (\extinput);
$\epsilon(I^\sigma)\subseteq\mathfrak p$ is required. Holds on $3_1$
\cite[Cor.~11]{sikora} and torus knots \cite[Thm.~1]{tran} (\litmatch).\tabularnewline
\addlinespace[3pt]
\raggedright Garoufalidis's strong AJ \cite[Conj.~2, Prop.~1.5]{gar}:
$\epsilon(\widehat A)\asymp A$ ($\widehat A$, not $\widehat P$) &
\raggedright $\overline{\mathcal T}_K=0\implies\epsilon(\widehat A)\mid A$
via $\epsilon(\widehat A)\mid\epsilon(\widehat P)$ \cite[Lem.~4.4]{le} (upper
bound only; lower bound needs a separate argument, e.g.\ sufficient
$\widehat P=\widehat A$) &
\raggedright Recurrence upper divisibility Tier~A (Thm.~\ref{thm:rec}); lower
bound for $\widehat A$ lies outside Thm.~\ref{thm:dk} (sufficient equality
$\widehat P=\widehat A$ is external, \extinput). Fails on $8_{11}$ where
$\widehat P=\widehat A$ has $(L+M^6)^2$ (\cite[Thms.~2, 13]{acuna},
\litmatch).\tabularnewline
\addlinespace[3pt]
\raggedright First-order multiplicity (Conjecture~D1):
$m_Y=\dim_{F_Y}\langle 1_Y\rangle_N$ &
\raggedright Beyond $\overline{\mathcal T}_K$: inspects the full $z$-power
torsion filtration on $H/U=(S/U)[z^\infty]$ (minimal Smith profile);
$\overline{\mathcal T}_K=(H/U)[z]$ is only its first layer &
\raggedright Refines localized radical AJ. Lower bound and minimal-Smith
equivalences Tier~A (Thm.~\ref{thm:d1}); upper bound open (\unformalized),
exact on $8_{11}$ (\unformalized).\tabularnewline
\end{longtable}
\endgroup

Notice that Garoufalidis's strong AJ conjecture \cite[Conj.~2 and
Prop.~1.5]{gar} concerns the colored Jones recurrence polynomial $\widehat A$
rather than the peripheral generator $\widehat P$. Under L\^e's cleared
identity $\epsilon(\widehat A)\mid\epsilon(\widehat P)$ \cite[Lem.~4.4]{le}
(formalized algebraically in Theorem~\ref{thm:rec}, \extinput{} for the knot
match), vanishing of $\overline{\mathcal T}_K$ forces only the upper
divisibility $\epsilon(\widehat A)\mid A$ up to units, while obtaining a lower
bound on $\widehat A$ requires a separate argument (such as the sufficient
equality $\widehat P=\widehat A$, e.g., Acu\~na \cite[\S4]{acuna} on $8_{11}$,
\litmatch). Likewise, passing from the unlocalized radical
peripheral equality $\sqrt{\epsilon(P)}=\mathfrak p$ to Sikora's form
$\sqrt{\epsilon(I^\sigma)}=\mathfrak p$ \cite[Conj.~9]{sikora} requires both
$P\subseteq I^\sigma$ and $\epsilon(I^\sigma)\subseteq\mathfrak p$ (so that
$\mathfrak p/\epsilon(I^\sigma)$ is a quotient of
$\mathfrak p/\epsilon(P)\cong\mathcal T_K$); both inclusions are recorded as
Tier~B inputs in Table~\ref{tab:topology} (\extinput).

\subsection{Proofs of Theorems~\ref{thm:u}, \ref{thm:rad} and~\ref{thm:d1}}

\begin{proof}[Proof of Theorem~\ref{thm:u}]
We proceed in three steps.

\emph{Step 1: Skew Gauss lemma.}
By $h_{\rm kernel}$, an element $a\in\Skew(R)$ satisfies $r(ax)=0$ for some
nonzero $r\in R$ if and only if $a=c\,\beta(L)$ in $\Skew(K)$ for some
$c\in\Skew(K)$. Conversely, any integral left multiple $a=e\,\beta(L)$ with
$e\in\Skew(R)$ extends to the same relation in $\Skew(K)$, hence gives
$r(ax)=0$ for some nonzero $r\in R$. For the forward direction, clearing
denominators of $c$ in the DVR $R$ yields $\pi^n a=d\,\beta(L)$ in $\Skew(R)$
for some $n\ge0$ and $d\in\Skew(R)$. We show by induction on $n$ that
$a=e\,\beta(L)$ for some $e\in\Skew(R)$. When $n=0$, this holds immediately
with $e=d$. When $n>0$, reducing modulo $\pi$ gives $0=\bar d\,\bar\beta(L)$
in the domain $k_R[L^{\pm1}]$; since $\bar\beta\ne0$ ($h_{\rm primitive}$), we
get $\bar d=0$, so $d=\pi d'$ for some $d'\in\Skew(R)$. Cancelling $\pi$ gives
$\pi^{n-1}a=d'\,\beta(L)$, completing the induction. Thus the $R$-torsion
annihilator of $x$ in $\Skew(R)$ is the principal left ideal
$\Skew(R)\beta(L)$.

\emph{Step 2: Unit endpoint coefficients.}
Fix a sign $\varepsilon\in\{+1,-1\}$ and define the weight $w(L^k)=\varepsilon k$.
Consider the ascending chain of $R$-submodules of $V$ formed by elements
$ax$ where $a\in\Skew(R)$ has all nonzero terms of weight strictly less than
$n$. Because $V$ is finite over the Noetherian ring $R$, this chain
stabilizes at some $n\ge0$. Consequently, there exists $a\in\Skew(R)$ with
$ax=0$, coefficient~$1$ at weight~$n$, and support bounded above by $n$ in
weight~$w$.
By Step~1, $a=c\,\beta(L)$ for some $c\in\Skew(R)$. Comparing the unique
term of maximal $w$-weight in the product $c\,\beta(L)$ shows that
$1=c_{\rm top}\,\tau^k(\beta_{\rm ext})$, where $\beta_{\rm ext}$ is the
extreme coefficient of $\beta$ in direction $w$. Hence $\tau^k(\beta_{\rm ext})$,
and therefore $\beta_{\rm ext}$ itself, is a unit in $R$.
Taking $\varepsilon=+1$ shows that the leading coefficient of $\beta$ is a
unit (whence $\deg\bar\beta=\deg\beta$); taking $\varepsilon=-1$ (using
$\beta(0)\ne0$) shows that $\beta(0)$ is a unit.

\emph{Step 3: Characteristic-polynomial divisibility.}
Let $W=V/V_{\rm tors}$. Since $\tau$ is an automorphism, $L$ preserves
$V_{\rm tors}$ and induces a $\tau$-semilinear map $g$ on the finite
torsion-free (hence free) $R$-module $W$. Reduction gives a surjection
$\overline V\twoheadrightarrow\overline W$ intertwining $L_V$ with $L_W$, so
$\charpoly(L_W)\mid\charpoly(L_V)$.
Let $C=\Skew(R)\cdot[x]\subseteq W$ be the cyclic $R$-submodule; $C$ is
$g$-stable and free of rank $n\le\operatorname{rank}(W)$. By Smith normal
form for $C\subseteq W$, choose aligned bases of $W$ and $C$ with
$b_{C,j}=a_j b_{W,j}$ ($1\le j\le n$, $a_j\ne0$). In this basis, the matrix
of $g$ on $W$ is block upper-triangular with upper-left block $P$ satisfying
$P\,\tau(\operatorname{diag}(a))=\operatorname{diag}(a)\,B$, where $B$ is the
matrix of $g|_C$. By Theorem~\ref{thm:dvr}, $\charpoly(\bar B)=\charpoly(\bar P)$,
so block triangularity gives $\charpoly(L_C)=\charpoly(\bar P)\mid\charpoly(L_W)$.

Finally, lift $\charpoly(L_C)\in k_R[X]$ to $p\in R[X]$. By Cayley--Hamilton
on $\overline C$, $p(L)[x]\in\pi C$, so $p(L)[x]=\pi b[x]$ for some
$b\in\Skew(R)$. Thus $(p(L)-\pi b)x\in V_{\rm tors}$, so Step~1 gives
$p(L)-\pi b=c\,\beta(L)$ in $\Skew(R)$. Reducing modulo $\pi$ gives
$\charpoly(L_C)=\bar c\,\bar\beta$ in $k_R[L^{\pm1}]$. Because $\beta(0)$ is
a unit, $\bar\beta(0)\ne0$, so $\bar\beta$ is coprime to $X$; Laurent
divisibility therefore implies polynomial divisibility
$\bar\beta\mid\charpoly(L_C)\mid\charpoly(L_W)\mid\charpoly(L_V)$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.TheoremU.theoremU}.}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rad}]
Set $C=\coker\Theta=S/\operatorname{im}\Theta$. By $h_\epsilon$, $h_s$,
$h_{\rm ker}$ and $\mathrm{commutes}$, the composite $S\xrightarrow{\rho}s\to Q$
kills $\operatorname{im}\Theta$ and $zS$, inducing a $B$-linear isomorphism
$C/zC\xrightarrow{\sim}Q$.

Complete $C$ at the ideal $(z)\subset k[z]$ to form $X=\widehat C$. The
$k[z]$-linear action of $B$ on $C$ extends continuously to $X$, commuting
with the action of the completion $\widehat{k[z]}\cong k[[z]]$.
Since $Q\cong C/zC$ is finite-dimensional over $k$ ($h_D$), lifting a
$k$-basis of $C/zC$ to $C$ defines a $k[z]$-linear map from a finite free
$k[z]$-module $k[z]^d$ to $C$ whose reduction modulo $z$ is surjective;
passing to $(z)$-adic completions gives a surjective $k[[z]]$-linear map
$k[[z]]^d\twoheadrightarrow X$ (equivalently, by successive lifting modulo
$z^n$), so $X$ is finitely generated over $k[[z]]$.
Base-changing to $G=\Frac(k[[z]])$ makes $V=G\otimes_{k[[z]]}X$ a
finite-dimensional module over $G\otimes_{k[z]}B$. By $h_{\rm generic}$,
$V=0$, so every generator of $X$ is killed by a power of $z$. Hence $z^n X=0$
for some $n\ge0$, which forces $X$ to be finite-dimensional over $k$ and
therefore of finite length as a $B$-module.

Because $C$ is a quotient of $S$, it is finite over the Noetherian ring $A$
($h_F$), so the ascending chain $\ker(z^d\colon C\to C)$ stabilizes at some
$m\ge0$. Setting $t=\max(n,m)$ and using $C/z^{t+1}C\cong X/z^{t+1}X$ shows
that the completion map $C\to X$ restricts to $B$-linear isomorphisms
$C[z]\xrightarrow{\sim}X[z]$ and $C/zC\xrightarrow{\sim}X/zX$: for
injectivity on $C[z]$, any $c\in C[z]$ mapping to $0$ in $X$ satisfies
$c=z^{t+1}y$, whence $z^{t+2}y=0$, so $z^m y=0$ and $c=0$; for surjectivity,
any $y\in X[z]$ lifts to $x\in C$ with $zx=z^{t+1}w$, and $x-z^t w\in C[z]$
maps to $y$.

On the finite-length $B$-module $X$, multiplication by the central element $z$
gives short exact sequences $0\to X[z]\to X\to zX\to 0$ and
$0\to zX\to X\to X/zX\to 0$. By Jordan--H\"older, $X[z]$ and $X/zX$ have the
same $B$-composition factors. Transporting along $C[z]\cong X[z]$ and
$Q\cong C/zC\cong X/zX$ gives the composition-factor match between
$\mathcal T_K=C[z]$ and $Q$ over $B$.
Because $\ker\epsilon=zB$ ($h_{\epsilon{\rm ker}}$) kills $\mathcal T_K$ and
$\epsilon$ is surjective ($h_\epsilon$), the $B$-action on $\mathcal T_K$
descends to an $E$-action; restriction along the surjection $\epsilon$
preserves and reflects composition series, yielding the same match over $E$.

For the radical equality, $\mathrm{commutes}$ gives
$\epsilon(P)\subseteq\mathfrak p_s$, hence
$\sqrt{\epsilon(P)}\subseteq\sqrt{\mathfrak p_s}$. Conversely, let
$t=\epsilon(a)\in\mathfrak p_s$. Then $\rho(\Theta(a))=\theta(\epsilon(a))=0$,
so $\Theta(a)=zs_0$ for some $s_0\in S$ by $h_{\rm ker}$. In $C$,
$z[s_0]=[\Theta(a)]=0$, so $[s_0]\in\mathcal T_K$. Since $a$ annihilates $Q$ and $\mathcal T_K$ has the same $B$-composition
factors as $Q$, $a$ itself annihilates every successive quotient of a
composition series $0=M_0\subset M_1\subset\cdots\subset M_r=\mathcal T_K$,
lowering each step $M_j$ into $M_{j-1}$. Iterating $r$ times gives
$a^r\mathcal T_K=0$. In particular
$a^r s_0=\Theta(b)$ for some $b\in B$, whence
$\Theta(a^{r+1})=a^r(zs_0)=z\Theta(b)=\Theta(zb)$ and $a^{r+1}-zb\in P$.
Applying $\epsilon$ kills $zb$, giving
$t^{r+1}=\epsilon(a^{r+1}-zb)\in\epsilon(P)$ and hence
$t\in\sqrt{\epsilon(P)}$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.RadicalD1.tor\_cokernel},
\lean{radical\_aj}.}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:d1}]
Fix an index $i$ and abbreviate $A=A_i$, $m=m_i$, $b=b_i$, $K=k_R[X]/(A)$
and $V=\ker A(\bar L_H)\subseteq\bar H$. Let $W\subseteq V$ be the smallest
$K$-subspace containing $b$ and stable under $N$.

\emph{Step 1: Curve invariance.}
Since $Q\mid A E_i$ and $Q(\bar L_H)=0$ (as $\bar H\hookrightarrow\bar S$ by
saturation), the projector $P_i=E_i(\bar L_H)$ maps $\bar H$ into $V$, so
$b=P_i(\bar x)\in V$. Because $A\mid E_i-1$, $P_i$ restricts to the identity
on $V$. Lift $E_i$ to $a\in\Skew(R)$; the commutator $Q_{\rm lift}a-aQ_{\rm lift}$
reduces to $0$ in $k_R[L^{\pm1}]$, so it equals $zc$ for some $c\in\Skew(R)$.
Dividing by $z$ gives $N(P_i y)=P_i(Ny)+\bar c(\bar L_H)y$ for all
$y\in\bar H$. For $y\in V$, applying $P_i$ to $Ny=P_i(Ny)+\bar c(\bar L_H)y$
and using $P_i^2=P_i$ and $P_i\bar c=\bar c P_i$ yields $\bar c(\bar L_H)y=0$,
so $Ny=P_i(Ny)\in V$.

\emph{Step 2: Exponents and equivalence of (2), (3) and (4).}
Every ideal of the local principal ideal ring $k_R[X]/(A^m)$ is generated by
$A^e$ for a unique $0\le e\le m$. Thus $J_{j,i}=(A^{e_j})$ for unique
$0\le e_j\le m$ ($j\ge0$). Since $J_0=k_R[X]$ (as $1\cdot x=z^0 x$), we have
$e_0=0$. For $J_1$, any $p\in J_1$ has a lift $ax=zs$, reducing to
$p(\bar L_S)\bar x=0$, so $Q\mid p$ by $h_{\rm point}$; conversely, $h_Q$
gives $Q_{\rm lift}x\in zS$ and hence $Q\in J_1$, so $J_1=(Q)$ and $e_1=1$.
If $z^n H\subseteq U$, then $J_{n+1}\subseteq(\bar\beta)$ via the isomorphism
$E\colon k_R[X]/(\bar\beta)\xrightarrow{\sim}\bar U$ from the proof of
Theorem~\ref{thm:smith}, so $e_{n+1}=m$. Moreover $J_{j+1}\subseteq J_j$ and
$Q J_j\subseteq J_{j+1}$ (multiplying an order-$j$ lift by $Q_{\rm lift}$),
giving $e_j\le e_{j+1}\le e_j+1$ for all $j\ge0$.
Since $\dim_{k_R} J_{j,i}=\deg(A)(m-e_j)$ and $J_{j,i}=0\iff e_j=m$, a direct
check on the step-one sequence $(e_j)$ shows that each of (2), (3) and (4) is
equivalent to the identity $e_j=\min(j,m)$ for every $j\ge0$.

\emph{Step 3: Filtration of $V$ and the bound $d_i\le m_i$.}
Define an ascending filtration of $K$-subspaces of $V$ by
\[
  \mathrm{Fil}_j=\{y\in V : y=\bar s\text{ for some }s\in H\text{ and }
  u\in U\text{ with }z^j s=zu\},
\]
so $\mathrm{Fil}_0=0$ and, for $j\ge0$,
$\mathrm{Fil}_{j+1}=\{y\in V : y=\bar s\text{ for some }s\in H\text{ with }
z^j s\in U\}$.
Choose a CRT polynomial $C\in k_R[X]$ satisfying
$C\equiv\delta_{li}\pmod{A_l^{m_l}}$ for all $l$; then $Q\mid C-E_i$, so
$C(\bar L_H)=E_i(\bar L_H)$ maps $\bar H$ into $V$ and restricts to the
identity on $V$.
Using $E$ as in Theorem~\ref{thm:smith} (via the lift correction of that
proof), a vector $y\in V$ lies in $\mathrm{Fil}_{j+1}$ iff there exist
$p\in J_j$ and an order-$j$ lift $a\in\Skew(R)$, $s\in H$ with $\bar a=p(L)$,
$ax=z^j s$ and $\bar s=y$.
Given such a lift $(p,a,s)$ for $y\in V$, we claim that
$y\in\mathrm{Fil}_j\iff p\in J_{j+1}$.
Indeed, if $p\in J_{j+1}$, take $b\in\Skew(R)$ and $t\in H$ with
$\bar b=p(L)$ and $bx=z^{j+1}t$; then $a-b=zc$ for some $c\in\Skew(R)$, so
$z^j(s-zt)=ax-bx=zcx$ with $\overline{s-zt}=\bar s=y$ and $cx\in U$, giving
$y\in\mathrm{Fil}_j$.
Conversely, if $y\in\mathrm{Fil}_j$, pick $s'\in H$ with $\bar s'=y$ and
$u=cx\in U$ ($c\in\Skew(R)$) with $z^j s'=zu$. Since $\bar s=\bar s'$, we
have $s-s'=zv$ for some $v\in H$; then $a'=a-zc$ still reduces to $p(L)$ and
satisfies $a'x=z^j s-z^j s'=z^{j+1}v$, so $p\in J_{j+1}$.

From this previous-layer test, any vector $v\in V$ represented at order $j$ by
$p_0\in J_j$ satisfies $\mathrm{Fil}_{j+1}=\mathrm{Fil}_j+K\cdot v$ provided
that for every $q\in J_j$ there exists $t\in k_R[X]$ with
$Cq-tp_0\in J_{j+1}$: for any $y\in\mathrm{Fil}_{j+1}$ represented by
$q\in J_j$, multiplying the lifts by skew lifts of $C$ and $t$ and subtracting
represents $C(\bar L_H)y-t(\bar L_H)v=y-(t\bmod A)\cdot v$ by
$Cq-tp_0\in J_{j+1}$, placing $y-(t\bmod A)\cdot v$ in $\mathrm{Fil}_j$.
For each $j\ge0$, since $CA^{e_j}\in J_j$, take an order-$j$ lift for
$CA^{e_j}$ with reduced vector $y_0\in\bar H$, and set
$g_j=C(\bar L_H)y_0\in V$; multiplying the lift by a skew lift of $C$
represents $g_j$ by $C^2 A^{e_j}\in J_j$.
Given any $q\in J_j$, write $q\equiv tA^{e_j}\pmod{A^m}$ for some
$t\in k_R[X]$. Then $Cq\equiv t(C^2 A^{e_j})\pmod{A_l^{m_l}}$ for every $l$
(for $l=i$ both reduce to $tA^{e_j}$, and for $l\ne i$ both vanish because
$A_l^{m_l}\mid C$), so $\bar\beta\mid Cq-tC^2A^{e_j}$ and thus
$Cq-tC^2A^{e_j}\in(\bar\beta)\subseteq J_{j+1}$.
Hence $\mathrm{Fil}_{j+1}=\mathrm{Fil}_j+K\cdot g_j$, and the previous-layer
test gives $g_j\in\mathrm{Fil}_j\iff C^2A^{e_j}\in J_{j+1}\iff
A^{e_{j+1}}\mid A^{e_j}\iff e_{j+1}=e_j$.
Induction on $j$ therefore gives $\dim_K\mathrm{Fil}_j=e_j$. Since
$z^n H\subseteq U$ forces $\mathrm{Fil}_{n+1}=V$ and $e_{n+1}=m$, we obtain
$\dim_K V=m$. As $W\subseteq V$, it follows that
$d_i=\dim_K W\le\dim_K V=m$.

\emph{Step 4: Equivalence of (1) with $e_j=\min(j,m)$.}
We have $b\in\mathrm{Fil}_1$ (represented by $C\in J_0$), and multiplying an
order-$j$ lift by $Q_{\rm lift}$ yields $N(\mathrm{Fil}_{j+1})\subseteq
\mathrm{Fil}_{j+2}$ for all $j\ge0$.
Suppose first that $d_i=m$, so $W=V$. If $e_{j+1}=e_j<m$ for some $j\ge1$,
then $\dim_K\mathrm{Fil}_{j+1}=\dim_K\mathrm{Fil}_j$ forces
$\mathrm{Fil}_{j+1}=\mathrm{Fil}_j$, whence $N(\mathrm{Fil}_j)\subseteq
\mathrm{Fil}_{j+1}=\mathrm{Fil}_j$. Since $b\in\mathrm{Fil}_1\subseteq
\mathrm{Fil}_j$, minimality of $W$ gives $V=W\subseteq\mathrm{Fil}_j$,
contradicting $\dim_K\mathrm{Fil}_j=e_j<m$. Thus $e_{j+1}=e_j+1$ whenever
$e_j<m$, so $e_j=\min(j,m)$ for all $j$.

Conversely, suppose $e_j=\min(j,m)$ for all $j$. For each $j<m$, the iterate
$N^j(b)\in W$ is represented at order $j$ by $Q^j C\in J_j$. Given any
$q\in J_j$, write $q\equiv rA^j\pmod{A^m}$ for some $r\in k_R[X]$. Because
$Q/A$ is coprime to $A$, choose $t\in k_R[X]$ with
$t(Q/A)^j\equiv 1\pmod{A^m}$. Then $Cq\equiv (rt)(Q^j C)\pmod{A_l^{m_l}}$ for
every $l$ (for $l=i$ both reduce to $rA^j$, and for $l\ne i$ both vanish), so
$\bar\beta\mid Cq-(rt)(Q^j C)$ and hence $Cq-(rt)(Q^j C)\in J_{j+1}$.
The spanning criterion from Step~3 therefore gives
$\mathrm{Fil}_{j+1}=\mathrm{Fil}_j+K\cdot N^j(b)$. Induction on $j\le m$ shows
$\mathrm{Fil}_m\subseteq W$; since $\dim_K\mathrm{Fil}_m=e_m=m=\dim_K V$, we
conclude $W=V$ and $d_i=m$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.D1Core.curve\_invariant},
\lean{d1Core}.}
\end{proof}

\subsection{Factorwise bounds, first-order bridge, and the quantum torus relation}\label{sec:derivedkernel-companions}

We next record the three companion results of \lean{Lib.SL2.DerivedKernel}:
extracting factorwise multiplicity bounds from Theorem~\ref{thm:u} on a finite
reduced classical fibre, discharging the residue-kernel and integral-lift
hypotheses of Theorem~\ref{thm:d1}, and establishing the determinant
obstruction for the full quantum torus relation.

For a field $F$, a finite commutative $F$-algebra $A$, a unit $\ell\in A^\times$
and a polynomial $p\in F[X]$, define the covering degree
\[
  \operatorname{coveringDegree}(\ell,p)
  = \sum_{\substack{\mathfrak m\in\operatorname{MaxSpec}(A)\\
    \minpoly_F(\ell\bmod\mathfrak m)=p}}
    \frac{[A/\mathfrak m:F]}{\deg p}
  \in \mathbb N,
\]
where $\operatorname{MaxSpec}(A)$ is finite because $A$ is Artinian.

\begin{theorem}[Squarefree minimal polynomial and factorwise bounds; via Theorem~\ref{thm:u}, standard algebra]\label{thm:factorwise}
\leavevmode
\begin{enumerate}
\item Let $F$ be a field, $A$ a reduced commutative $F$-algebra, and
  $\ell\in A$ integral over $F$. Then $\minpoly_F(\ell)$ is squarefree.
\item Assume $A$ is finite and reduced over $F$, $\ell\in A^\times$, and
  $f\in F[X]$ satisfies the divisibility sandwich
  \[
    \minpoly_F(\ell)\mid f\mid \charpoly(\operatorname{lmul}_\ell).
  \]
  Then $\minpoly_F(\ell)$ is squarefree, and for every monic irreducible
  $p\in F[X]$ (\lean{FactorwiseBounds}):
  \begin{align*}
    p\mid f &\iff p\mid\minpoly_F(\ell),\\
    p\mid\minpoly_F(\ell) &\implies 1\le\operatorname{mult}_p(f),\\
    \operatorname{mult}_p(f) &\le \operatorname{coveringDegree}(\ell,p).
  \end{align*}
\item In the DVR setting of Theorems~\ref{thm:u} and~\ref{thm:class}, assume
  $V$ is finite and torsion-free over $R$, $C$ is a finite reduced commutative
  $k_R$-algebra, $\tau$, $\pi$ ($h_\pi$, $h_{\rm fix}$, $h_\tau$),
  $h_{\rm coeff}$, $x\in V$ and $\beta\in R[X]$ satisfy $h_{\rm constant}$,
  $h_{\rm primitive}$ and $h_{\rm kernel}$, and
  $e\colon k_R\otimes_R V\xrightarrow{\sim} C$ is a $k_R$-linear isomorphism
  satisfying $h_L$ (carrying $L_V$ to multiplication by $\ell\in C^\times$)
  and $h_{\rm point}$ ($e(1\otimes x)=1$). Then $\bar\beta\in k_R[X]$
  satisfies \lean{FactorwiseBounds} with respect to $\ell$.
\end{enumerate}
\end{theorem}

\noindent\emph{Context.} Extracting multiplicity bounds from a reduced Artinian fibre combines
Theorem~\ref{thm:u} with standard commutative algebra; formalized here.

\begin{proof}
For (1), integrality of $\ell$ makes $m=\minpoly_F(\ell)$ nonzero. If
$q^n\in(m)$ for $q\in F[X]$, then $q(\ell)^n=0$ in the reduced algebra $A$,
hence $q(\ell)=0$ and $m\mid q$. Thus the ideal $(m)\subset F[X]$ is radical,
so $m$ is squarefree.

For (2), $\charpoly(\operatorname{lmul}_\ell)$ is monic over the field $F$ and
hence nonzero, so $f\mid\charpoly(\operatorname{lmul}_\ell)$ forces $f\ne 0$.
Since $A$ is finite over $F$, it is Artinian with finitely many maximal ideals
and $\ell$ is integral over $F$, so $\minpoly_F(\ell)$ is squarefree by~(1).
Fix a monic irreducible (hence prime) polynomial $p\in F[X]$. For each
$\mathfrak m\in\operatorname{MaxSpec}(A)$, put
$q_{\mathfrak m}=\minpoly_F(\ell\bmod\mathfrak m)$ and
$d_{\mathfrak m}=[A/\mathfrak m:F]/\deg q_{\mathfrak m}$. Since reduction
$A\to A/\mathfrak m$ is an $F$-algebra homomorphism, $\minpoly_F(\ell)$ kills
$\ell\bmod\mathfrak m$, so $q_{\mathfrak m}\mid\minpoly_F(\ell)$. By
Theorem~\ref{thm:reduced},
$\charpoly(\operatorname{lmul}_\ell)=\prod_{\mathfrak m} q_{\mathfrak m}^{d_{\mathfrak m}}$.
If $p\mid\minpoly_F(\ell)$, transitivity with $\minpoly_F(\ell)\mid f$ gives
$p\mid f$; conversely, if $p\mid f$, then
$p\mid\prod_{\mathfrak m} q_{\mathfrak m}^{d_{\mathfrak m}}$, so primality of
$p$ gives $p\mid q_{\mathfrak m}$ for some $\mathfrak m$, hence
$p\mid q_{\mathfrak m}\mid\minpoly_F(\ell)$. Whenever $p\mid\minpoly_F(\ell)$,
we have $p\mid f$ and $f\ne 0$, so $\operatorname{mult}_p(f)\ge 1$. Finally,
because $p$ and each $q_{\mathfrak m}$ are monic and irreducible,
$p\mid q_{\mathfrak m}$ holds if and only if $p=q_{\mathfrak m}$. Taking
$p$-adic multiplicities in $\charpoly(\operatorname{lmul}_\ell)=\prod_{\mathfrak m} q_{\mathfrak m}^{d_{\mathfrak m}}$
yields
\[
  \operatorname{mult}_p(\charpoly(\operatorname{lmul}_\ell))
  = \sum_{\mathfrak m\colon q_{\mathfrak m}=p} d_{\mathfrak m}
  = \operatorname{coveringDegree}(\ell,p),
\]
and $f\mid\charpoly(\operatorname{lmul}_\ell)$ gives
$\operatorname{mult}_p(f)\le\operatorname{coveringDegree}(\ell,p)$.

For (3), Theorems~\ref{thm:u} and~\ref{thm:class} supply
$\minpoly_{k_R}(\ell)\mid\bar\beta\mid\charpoly(L_V)=
\charpoly(\operatorname{lmul}_\ell)$, and~(2) applies directly to $f=\bar\beta$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.DerivedKernel.reduced\_minpoly\_squarefree},\\
\lean{factorwise\_of\_sandwich}, \lean{theoremU\_factorwise}.}
\end{proof}

\begin{theorem}[Minimal polynomial, residue kernel, and integral lift;
new packaging]\label{thm:resbridge}
\leavevmode
\begin{enumerate}
\item Let $F$ be a field, $A$ a finite commutative $F$-algebra,
  $\ell\in A^\times$, and $f,Q\in F[X]$. Suppose $f$ satisfies
  \lean{FactorwiseBounds} with respect to $\ell$, $Q$ is monic and squarefree,
  and for every monic irreducible $p\in F[X]$, $p\mid Q\iff p\mid f$. Then
  $\minpoly_F(\ell)=Q$.
\item In the DVR setting with $\tau$, $h_\tau$, $h_{\rm coeff}$, $x\in V$, a
  commutative $k_R$-algebra $C$, and a $k_R$-linear isomorphism
  $e\colon k_R\otimes_R V\xrightarrow{\sim} C$ satisfying $h_L$ (carrying
  $L_V$ to multiplication by $\ell\in C^\times$) and $h_{\rm point}$
  ($e(1\otimes x)=1$), if $Q=\minpoly_{k_R}(\ell)$, then $Q(L_V)=0$ on
  $k_R\otimes_R V$ and, for every $p\in k_R[X]$,
  \[
    p(L_V)(1\otimes x)=0 \iff Q\mid p.
  \]
\item For any DVR $R$, automorphism $\tau$ satisfying $h_\tau$, and
  $Q\in k_R[X]$, there exists $Q_{\rm lift}\in\Skew(R)$ whose reduction in
  $k_R[L^{\pm1}]$ equals $Q(L)$.
\end{enumerate}
\end{theorem}

\noindent\emph{Context.} Algebraic bridge discharging the first-order inputs of
Theorem~\ref{thm:d1} from Theorem~\ref{thm:factorwise}; formalized here.

\begin{proof}
For (1), both $P=\minpoly_F(\ell)$ and $Q$ are monic and squarefree, so their
multisets of monic irreducible factors in the UFD $F[X]$ have no duplicates.
By \lean{FactorwiseBounds} and the hypothesis, a monic irreducible $p$ divides
$P$ if and only if $p\mid f$, if and only if $p\mid Q$. Hence $P$ and $Q$ have
the same multiset of monic irreducible factors and are therefore associated;
being monic, $P=Q$.

For (2), conjugation by $e$ gives a $k_R$-algebra isomorphism
$\operatorname{End}_{k_R}(k_R\otimes_R V)\xrightarrow{\sim}
\operatorname{End}_{k_R}(C)$ sending $L_V$ to $\operatorname{lmul}_\ell$, and
therefore sending $p(L_V)$ to $\operatorname{lmul}_{p(\ell)}$ for every
$p\in k_R[X]$. Since $Q=\minpoly_{k_R}(\ell)$ satisfies $Q(\ell)=0$,
injectivity of conjugation gives $Q(L_V)=0$. For any $p\in k_R[X]$, evaluating
the conjugated identity at $e(1\otimes x)=1$ yields
$e(p(L_V)(1\otimes x))=p(\ell)\cdot 1=p(\ell)$; injectivity of $e$ gives
$p(L_V)(1\otimes x)=0\iff p(\ell)=0\iff Q\mid p$.

For (3), surjectivity of the residue map $R\twoheadrightarrow k_R$ allows us
to lift the coefficients of $Q$ to a polynomial $P\in R[X]$. Setting
$Q_{\rm lift}=P(L)\in\Skew(R)$, the coefficient reduction homomorphism
$\Skew(R)\to k_R[L^{\pm1}]$ sends $r\mapsto\bar r$ and $L\mapsto L$, hence
carries $Q_{\rm lift}$ to $Q(L)$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.DerivedKernel.minpoly\_eq\_of\_factorwise},\\
\lean{residue\_kernel}, \lean{exists\_toResidueLaurent\_lift}.}
\end{proof}

Combined with Theorem~\ref{thm:factorwise}, when $\bar\beta=\prod_i A_i^{m_i}$
is factored into pairwise coprime monic irreducibles $A_i$, taking
$Q=\prod_i A_i$ immediately gives $\minpoly_{k_R}(\ell)=Q$ and supplies the
residue-kernel hypotheses $h_Q$, $h_{\rm point}$ and the integral lift
$Q_{\rm lift}$ required by Theorem~\ref{thm:d1}.

\begin{theorem}[Determinant obstruction for the quantum torus relation; standard]\label{thm:qrel}
Let $K$ be a field, $Q$ a $K$-algebra, and $q\in K$ an element satisfying
$q^n\ne 1$ for every integer $n>0$. If there exist units $L,M\in Q^\times$
with $LM=q\cdot(ML)$, then $Q$ has no nonzero finite-dimensional
$K$-vector-space module with compatible $K$-action
(\lean{RadicalD1.NoFiniteDimensionalModules K Q}).
\end{theorem}

\noindent\emph{Context.} Standard determinant argument for a $q$-commuting pair of units;
formalized here.

\begin{proof}
Let $U$ be a $Q$-module that is finite-dimensional of dimension $n=\dim_K U$
over $K$ with compatible $K$-action, and let $\rho\colon Q\to\operatorname{End}_K(U)$
be the induced $K$-algebra homomorphism. Since $L$ and $M$ are units in $Q$,
$\rho(L)$ and $\rho(M)$ are invertible, so $\det\rho(L)\det\rho(M)\ne 0$.
Taking determinants of $\rho(L)\rho(M)=q\,\rho(M)\rho(L)$ gives
\[
  \det\rho(L)\det\rho(M)=q^n\det\rho(M)\det\rho(L).
\]
Cancelling the nonzero scalar $\det\rho(L)\det\rho(M)$ yields $q^n=1$. Because
$q^m\ne 1$ for all $m>0$, this forces $n=0$, so $U=0$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.DerivedKernel.noFiniteDimensionalModules\_of\_quantum\_relation}.}
\end{proof}

Theorem~\ref{thm:qrel} establishes finite-dimensional module vanishing for any
algebra carrying the full quantum torus relation $LM=qML$. Reconciling the
parameter conventions between \lean{Common.QuantumTorus} ($LM=q^2ML$,
Theorem~\ref{thm:qt}) and \lean{noFiniteDimensionalModules\_of\_quantum\_relation}
($LM=qML$, Theorem~\ref{thm:qrel}) is immediate via
$q_{\mathrm{DK}}=q_{\mathrm{QT}}^2$, which is not a root of unity if and only
if $q_{\mathrm{QT}}$ is not a root of unity. Passing from the
full quantum torus to its inversion-invariant subalgebra $T^\sigma$ (as used
in Theorem~\ref{thm:rad}) requires a separate finite-dimensional module
transfer, which remains unformalized (Tier~C, \unformalized).

\section{Tier B: topology inputs and interface}\label{sec:tierb}

Assuming the published inputs in Table~\ref{tab:topology}
(Appendix~\ref{app:ledgers}) supply the stated algebraic hypotheses for a
knot, Tier~A implies the specialized peripheral and recurrence divisibilities
by the longitude characteristic polynomial, and with the torsion-free
classical comparison (Theorem~\ref{thm:class}), the minimal polynomial also
divides the specialized peripheral generator (\extinput).

In the proposed geometric comparison, $A$ is the reduced $A$-polynomial
including the abelian factor, and $A_{\mathrm{BZ}}$ is the Boyer--Zhang
polynomial \cite[\S3.1]{bc}, in which each nonabelian one-dimensional
character component with one-dimensional boundary image contributes its
boundary polynomial to the power of its restriction degree, while the abelian
factor $L-1$ is counted separately. Assume the classical fibre is reduced,
that the minimal polynomial matches the irreducible longitude factors of $A$
surviving in $\mathbb C(M)[L^{\pm1}]$ (using L\^e--Tran \cite[Cor.~2.3 and
Prop.~2.4]{letran}, where $B_K$ is $A_K$ stripped of its $M$-factor and
$B_K=A_K$ for small knots), and that the component-to-maximal-ideal, descent
and abelian-factor identifications matching $\charpoly(\operatorname{lmul}_\ell)$
to $(L-1)A_{\mathrm{BZ}}$ in Table~\ref{tab:topology} hold (\extinput).
Conditionally on these hypotheses, the algebraic sandwich from
Theorems~\ref{thm:u}, \ref{thm:class}, \ref{thm:reduced} and~\ref{thm:factorwise}
gives, in $\mathbb C(M)[L^{\pm1}]$,
\[
  A\mid\epsilon(\widehat P)\mid (L-1)A_{\mathrm{BZ}} .
\]
On each irreducible longitude factor of $A$ surviving in
$\mathbb C(M)[L^{\pm1}]$, the peripheral multiplicity lies between $1$ and
the total restriction degree contributed by the components above that curve,
including the abelian contribution where appropriate (\extinput).

The same conditional reading gives unlocalized equality of peripheral
radicals under $h_F$, $h_D$, $h_{\rm generic}$ and the specialization
conditions of Theorem~\ref{thm:rad} (\extinput). If the symmetric recurrence
ideal $I^\sigma$ (matching Sikora's invariant recurrence ideal $I_K^W$)
contains $P$ and satisfies $\epsilon(I^\sigma)\subseteq\sqrt{\mathfrak p_s}$,
the two inclusions and the radical equality give
$\sqrt{\epsilon(I^\sigma)}=\sqrt{\mathfrak p_s}$. With reduced $s$, where
$\mathfrak p_s=\ker\theta$ matches the classical $A$-ideal $A_K$, this is
the radical comparison $\sqrt{\epsilon(I_K^W)}=A_K$ of Sikora
\cite[Conj.~9]{sikora} (\litmatch). The inclusions for a knot are inputs in
Table~\ref{tab:topology} (\extinput).

The D1 lower bound requires the lattice, reduced classical comparison, and
factorization hypotheses of Theorems~\ref{thm:u}, \ref{thm:factorwise},
\ref{thm:resbridge} and~\ref{thm:d1}; given those inputs,
Theorems~\ref{thm:factorwise} and~\ref{thm:resbridge} derive $h_Q$,
$h_{\rm point}$ and the existence of an integral lift $Q_{\rm lift}$
algebraically (Tier~A), leaving only the knot-theoretic identifications in
Table~\ref{tab:topology} as external inputs (\extinput).

\subsection{ExternalTopologyInterface}\label{subsec:interface}
This promoted Tier~A module
(\lean{HQMath.\allowbreak SL2.\allowbreak External\allowbreak Topology\allowbreak Interface})
packages the external topology assumptions into seven hypothesis structures and
one abbreviation, together with $13$ wrapper theorems dispatching to
\lean{DerivedKernel}, \lean{RadicalD1}, \lean{TheoremU}, and \lean{D1Core}.
Lean certifies strictly that \emph{any instance of the hypothesis bundle yields
the promoted library conclusions}, never that any real knot's skein module is
an instance (\extinput). The promoted file also includes a concrete rank-two free
module witness over $\mathbb Q[z]$ for the unlocalized \lean{Specialization}
and \lean{KernelInput} bundles with a proper classical boundary image,
verifying algebraic non-vacuity without constructing a knot instance.

Before meridian localization (in the setting of Theorems~\ref{thm:dk}
and~\ref{thm:rad}, with $k[z]$-algebra map $j\colon A\to B$ for a commutative
Noetherian $k[z]$-algebra $A$ and an ideal $I\subseteq B$ playing the role of
\lean{recurrence}), the interface defines four structures:
\begin{itemize}
\item \lean{Specialization} ($\epsilon,\Theta,\rho$) records
  \lean{boundary\allowbreak Reduction} ($\epsilon$ surjective and
  $\ker\epsilon=zB$), \lean{classical\allowbreak Spec} ($\rho$ surjective and
  $\ker\rho=zS$), and \lean{peripheral\allowbreak Compatibility}
  ($\rho\circ\Theta=\theta\circ\epsilon$); matching a knot's torus skein
  specialization, classical exterior ring, and peripheral map is Tier~B
  (\extinput).
\item \lean{RadicalInput} ($\epsilon,\Theta,\rho,j$) extends
  \lean{Specialization} with \lean{finiteGen\_F} ($S$ finite over $A$ via $j$),
  \lean{finite\allowbreak Classical\allowbreak Cokernel\_D} ($Q=s/\theta(E)$
  finite-dimensional over $k$), and \lean{generic\allowbreak NoFinDim}
  (\lean{generic\allowbreak Module\allowbreak Vanishing k B}); matching a knot's
  meridian finiteness, finite classical cokernel, and generic vanishing is
  Tier~B (\extinput).
\item \lean{KernelInput} ($\epsilon,\Theta,\rho$) extends \lean{Specialization}
  by adding \lean{torsion\allowbreak Free\_T} ($S[z]=0$) and
  \lean{reduced\allowbreak CharRing} ($s$ reduced); matching a knot's
  $(1+t)$-torsion-freeness and reduced character ring is Tier~B (\extinput).
\item \lean{Symmetric\allowbreak Recurrence} ($\epsilon,\Theta,s,I$) bundles
  \lean{peripheral\_le} ($\ker\Theta\subseteq I$) and
  \lean{sikora\allowbreak Inclusion}
  ($\epsilon(I)\subseteq\sqrt{\mathfrak p_s}$); matching symmetric recurrence
  ideals and both inclusions to a knot is Tier~B (\extinput), and Sikora's
  Conjecture~9 \cite[Conj.~9]{sikora} is conjectural in general (proved for
  torus knots via Tran \cite[Lem.~2.5]{tran}) and entered strictly as a
  conditional input.
\end{itemize}

\begin{theorem}[Unlocalized interface wrappers; Tier~A, new packaging]\label{thm:iface-unloc}
In the unlocalized setting above:
\begin{enumerate}
\item \lean{Specialization} yields the exact sequence of
  Theorem~\ref{thm:dk}(1) (\lean{kernel\_\allowbreak sequence}); adding
  $S[z]=0$ yields the short exact sequence of Theorem~\ref{thm:dk}(2)
  (\lean{kernel\_\allowbreak short\_\allowbreak exact}); and
  \lean{Kernel\allowbreak Input} yields the exact and radical support criteria
  of Theorem~\ref{thm:dk}(3) (\lean{kernel\_\allowbreak criteria}).
\item \lean{Radical\allowbreak Input} gives the $B$- and $E$-module
  composition-factor match between $\mathcal T_K=(\coker\Theta)[z]$ and
  $Q=s/\theta(E)$ (\lean{radical\_\allowbreak composition\_\allowbreak factors})
  and unlocalized radical equality $\sqrt{\epsilon(P)}=\sqrt{\mathfrak p_s}$
  (\lean{radical\_aj}).
\item Under \lean{Radical\allowbreak Input}, hypothesis~\textup{(T)}
  ($S[z]=0$), and hypothesis~\textup{(Red)} ($s$ reduced),
  \[
    \epsilon(P)=\sqrt{\mathfrak p_s}
    \iff \theta\colon E\to s\text{ is surjective}
  \]
  (\lean{specialized\_\allowbreak eq\_\allowbreak radical\_\allowbreak iff\_\allowbreak surjective}).
\item Together with \lean{Symmetric\allowbreak Recurrence},
  \lean{Radical\allowbreak Input} implies
  $\sqrt{\epsilon(I)}=\sqrt{\mathfrak p_s}$
  (\lean{symmetric\_\allowbreak radical}).
\end{enumerate}
\end{theorem}

\noindent\emph{Context.} Formalizes the unlocalized topology-interface implications from the
promoted library modules; instantiating each bundle for a knot is Tier~B
(\extinput).

\begin{proof}
Items~(1) and~(2) dispatch directly to Theorems~\ref{thm:dk} and~\ref{thm:rad}.
For~(3), Theorem~\ref{thm:dk}(3) gives
$\epsilon(P)=\sqrt{\mathfrak p_s}\iff \mathcal T_K=0$, while
\lean{radical\_\allowbreak composition\_\allowbreak factors} matches
$B$-composition series of $\mathcal T_K$ and $Q=s/\theta(E)$, forcing
$\operatorname{length}_B(\mathcal T_K)=\operatorname{length}_B(Q)$; since
length zero is equivalent to vanishing, $\mathcal T_K=0\iff Q=0\iff\theta$ is
surjective. For~(4), \lean{sikora\allowbreak Inclusion} gives
$\sqrt{\epsilon(I)}\subseteq\sqrt{\mathfrak p_s}$, while
\lean{peripheral\_le} and \lean{radical\_aj} give
$\sqrt{\mathfrak p_s}=\sqrt{\epsilon(P)}\subseteq\sqrt{\epsilon(I)}$.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.ExternalTopologyInterface.kernel\_sequence},\\
\lean{kernel\_short\_exact}, \lean{kernel\_criteria},
\lean{radical\_composition\_factors},\\
\lean{radical\_aj}, \lean{specialized\_eq\_radical\_iff\_surjective},
\lean{symmetric\_radical}.}
\end{proof}

After meridian localization (in the DVR setting of Theorems~\ref{thm:u},
\ref{thm:rec}--\ref{thm:reduced}, and~\ref{thm:d1}, with DVR $R$, automorphism
$\tau$, uniformizer $\pi$, $\Skew(R)$-module $V$, marked vector $x\in V$,
$\beta\in R[X]$, classical $k_R$-algebra $C$, $k_R$-linear equivalence
$e\colon k_R\otimes_R V\xrightarrow{\sim} C$, unit $\ell\in C^\times$,
$g\in R$, and $\gamma,\alpha\in\Skew(R)$), the interface defines three
structures and one abbreviation:
\begin{itemize}
\item \lean{Localized\allowbreak Upper} ($\tau,\pi,\mathrm{action},x,\beta$)
  bundles \lean{finite\allowbreak Gen\_F} ($V$ finite over $R$),
  \lean{uniformizer} ($\pi$ irreducible, $\tau(\pi)=\pi$),
  \lean{residue\allowbreak Shift} ($h_\tau$),
  \lean{coefficient\allowbreak Compatible} ($h_{\rm coeff}$),
  \lean{normalization} ($\beta(0)\ne 0$, $\bar\beta\ne 0$), and
  \lean{generic\allowbreak Kernel} ($h_{\rm kernel}$); matching a knot's
  localized skein lattice, base change, normalization, and generic peripheral
  kernel is Tier~B (\extinput).
\item \lean{Localized\allowbreak Classical} ($h,e,\ell$) bundles
  \lean{reduced\allowbreak CharRing} ($C$ reduced) and
  \lean{classical\allowbreak Spec} ($e(L_V y)=\ell\,e(y)$ for all $y$,
  $e(1\otimes x)=1$); matching a knot's localized reduced classical fibre,
  longitude, and empty skein is Tier~B (\extinput).
\item \lean{Localized\allowbreak Torsion\allowbreak Free} ($R,V$) is an
  abbreviation for \lean{Module.\allowbreak IsTorsion\allowbreak Free} on $V$
  over $R$ (hypothesis~\textup{(T)} on the localized lattice; matching a knot's
  localized torsion-freeness is Tier~B, \extinput).
\item \lean{Recurrence\allowbreak Identity} ($\tau,\beta,g,\gamma,\alpha$)
  bundles \lean{recurrence\allowbreak Divides} ($\bar g\ne 0$ and
  $g\beta(L)=\gamma\alpha$ in $\Skew(R)$; matching the cleared recurrence
  identity to a knot is Tier~B, \extinput).
\end{itemize}

\begin{theorem}[Localized interface wrappers; Tier~A, new packaging]\label{thm:iface-loc}
In the localized setting above:
\begin{enumerate}
\item \lean{Localized\allowbreak Upper} yields unit endpoint coefficients of
  $\beta$, $\deg\bar\beta=\deg\beta$, and $\bar\beta\mid\charpoly(L_V)$
  (\lean{localized\_\allowbreak upper}).
\item \lean{Localized\allowbreak Upper},
  \lean{Localized\allowbreak TorsionFree}, and
  \lean{Localized\allowbreak Classical} yield
  \lean{DerivedKernel.\allowbreak Factorwise\allowbreak Bounds} for $\bar\beta$
  with respect to $\ell$ (\lean{localized\_\allowbreak factorwise}).
\item \lean{Localized\allowbreak Upper},
  \lean{Localized\allowbreak TorsionFree}, and the longitude and marked-vector
  identities of \lean{classical\allowbreak Spec} (without requiring $C$ to be
  reduced) yield $\charpoly(L_V)=\charpoly(\operatorname{lmul}_\ell)$ and
  $\minpoly_{k_R}(\ell)\mid\bar\beta$ (\lean{localized\_\allowbreak classical}).
\item \lean{Localized\allowbreak Upper} and
  \lean{Recurrence\allowbreak Identity} yield
  $\bar\alpha\mid\charpoly(L_V)$ in the Laurent ring $k_R[L^{\pm1}]$
  (\lean{localized\_\allowbreak recurrence}).
\item Given \lean{Localized\allowbreak Upper},
  \lean{Localized\allowbreak Torsion\allowbreak Free},
  \lean{Localized\allowbreak Classical}, and a factorization $F$ of
  $\bar\beta=\prod_i A_i^{m_i}$ into powers of distinct monic irreducibles
  with CRT projectors (\lean{D1Core.\allowbreak Factors}), there
  exist an integral lift $Q_{\rm lift}\in\Skew(R)$ reducing to
  $(\prod_i A_i)(L)$ and an additive divided operator $N\colon\bar H\to\bar H$
  satisfying \lean{Divided\allowbreak Rule} such that each curve factor $A_i$
  satisfies $d_i\le m_i$ and the four-way equivalence of $d_i=m_i$ with
  \lean{Minimal\allowbreak Smith}, \lean{Minimal\allowbreak Tower}, and
  \lean{Minimal\allowbreak Length} (\lean{first\_\allowbreak order}).
\item Under \lean{Localized\allowbreak Upper},
  \lean{Localized\allowbreak Torsion\allowbreak Free}, and a factorization $F$
  (\lean{D1Core.\allowbreak Factors}), there exist aligned Smith bases
  $b_{U,r}=\pi^{a_r}b_{H,r}$ of $U$ and $H$ satisfying
  \[
    \#\{r\colon a_r\ge j\}=\sum_i\dim_{k_R}J_{j,i}
    \qquad (j\ge 1)
  \]
  (\lean{smith\_\allowbreak tails}).
\end{enumerate}
\end{theorem}

\noindent\emph{Context.} Formalizes the localized topology-interface implications from the
promoted library modules; instantiating each bundle for a knot is Tier~B
(\extinput).

\begin{proof}
Items~(1), (3), (4), and~(6) dispatch directly to Theorems~\ref{thm:u},
\ref{thm:class}, \ref{thm:rec}, and~\ref{thm:smith}, respectively (with
finiteness of $C$ transported from \lean{finiteGen\_F} along $e$ in~(2)
and~(3)). Item~(2) dispatches to Theorem~\ref{thm:factorwise}(3). For~(5),
put $Q=\prod_i A_i$, which is monic, squarefree, and shares the same monic
irreducible divisors as $\bar\beta=\prod_i A_i^{m_i}$. Applying
Theorem~\ref{thm:resbridge}(1)
(\lean{minpoly\_\allowbreak eq\_\allowbreak of\_\allowbreak factorwise}) to
\lean{localized\_\allowbreak factorwise} gives $\minpoly_{k_R}(\ell)=Q$;
Theorem~\ref{thm:resbridge}(2) (\lean{residue\_\allowbreak kernel}) then
discharges both residue-kernel conditions $h_Q$ and $h_{\rm point}$, and
Theorem~\ref{thm:resbridge}(3)
(\lean{exists\_\allowbreak toResidue\allowbreak Laurent\_\allowbreak lift})
produces an integral lift $Q_{\rm lift}$ (all three in
\lean{Derived\allowbreak Kernel}). Theorem~\ref{thm:divide}
(\lean{D1Core.\allowbreak divided\allowbreak Operator}) constructs $N$, and
Theorem~\ref{thm:d1} (\lean{D1Core.\allowbreak d1Core}) gives the curvewise
lower bound and minimal-Smith equivalences.
\par\noindent{\footnotesize\emph{Lean:} \lean{HQMath.SL2.ExternalTopologyInterface.localized\_upper},\\
\lean{localized\_factorwise}, \lean{localized\_classical},
\lean{localized\_recurrence},\\
\lean{first\_order}, \lean{smith\_tails}.}
\end{proof}

Note in particular that \lean{localized\_\allowbreak recurrence} (via
\lean{recurrence\_\allowbreak dvd\_\allowbreak charpoly} in \lean{TheoremU})
yields only the \emph{upper} divisibility bound for a recurrence generator
$\widehat A$: obtaining a lower bound on $\widehat A$ requires a separate
argument beyond the interface (such as the sufficient equality
$\widehat P=\widehat A$, e.g., Acu\~na \cite[\S4]{acuna} on $8_{11}$,
\litmatch).

\section{Tier C: conjecture and computational evidence}\label{sec:tierc}

\subsection{Conjecture D1}\label{subsec:conjd1}
{\unformalized\par}

Consider a knot with a finite, free localized skein lattice at $z=1+t$
and a reduced classical longitude fibre. Assume the setup and
hypotheses of Theorem~\ref{thm:d1} for the empty skein and the localized
peripheral generator $\widehat P$. For each curve $Y$, let $A_Y$ be
its irreducible longitude factor over $\mathbb C(M)$,
$F_Y=\mathbb C(M)[L]/(A_Y)$ and $m_Y$ its exponent in the specialization
of $\widehat P$. Write $1_Y$ for the projection of the empty skein
and $\langle 1_Y\rangle_N$ for its smallest $N$-stable $F_Y$-subspace
in the curve fibre, with $N$ obtained by dividing a lift of $\prod_Y A_Y$
by $z$ on the saturated lattice and reducing. The conjecture is
\[
  m_Y=\dim_{F_Y}\langle 1_Y\rangle_N
  \quad\text{for every }Y.
\]
Theorem~\ref{thm:d1} certifies the lower bound
$\dim_{F_Y}\langle 1_Y\rangle_N\le m_Y$ for any instance of the algebraic
hypotheses; the upper inequality $m_Y\le\dim_{F_Y}\langle 1_Y\rangle_N$
remains open.

\subsection{The knot \texorpdfstring{$8_{11}$}{8(11)}}\label{subsec:811}
{\unformalized\par}

On the boundary curve $L+M^6$ of $8_{11}$ (whose two-bridge representatives
$K(27,10)$ and $b(27,19)$ agree via $10\cdot19\equiv1\pmod{27}$), Culler
\cite{culler} and Boden--Curtis \cite[\S3.2, pp.~25--27]{bc} established the
classical factor $L+M^6$ with exponent~$1$ in the reduced $A$-polynomial (by
factoring the Hoste--Culler data) and $(L+M^6)^3$ in the Boyer--Zhang
polynomial $A_{\mathrm{BZ}}$, explicitly leaving open whether the exponent~$3$
comes from a single curve mapped with degree~$3$ or from two or three curves.
On the quantum side, Acu\~na \cite[Thms.~2 and 13 and \S\S4--5]{acuna}
established equality of the localized order-$13$ generators
$\widehat P=\widehat A$ and exponent~$2$ in the primitive specialization of a
cleared representative (\litmatch). Our quantum
computation independently reproduces exponent~$2$ using exact transfer matrices
in the rank-$14$ two-bridge skein basis, and our classical longitude
characteristic-polynomial calculation reproduces Boden--Curtis's exponent~$3$.

Relative to the checked sources, this paper supplies two separate exact
calculations in characteristic zero on this curve. First, an explicit
$\mathrm{SL}_2$ restriction calculation via the Riley polynomial certifies that
a single absolutely irreducible degree-$3$ component lies over $L+M^6$ with
restriction degree~$3$ and excludes the degree-$10$ component from that
boundary factor, directly answering the one-component question of
Boden--Curtis; prior $\mathrm{PSL}_2$ component work for $K(27,19)$ appears in
Calegari--Dunfield \cite[\S7]{cd}, which uses Hilden--Lozano--Montesinos
\cite[\S6.4]{hlm} without establishing this $\mathrm{SL}_2$ boundary-degree
match (\litmatch).

Second, on the linear boundary curve $L+M^6=0$, the curve field is
$F_Y=\mathbb Q(M)[L]/(L+M^6)\cong\mathbb Q(M)$ (extending to $\mathbb C(M)$)
and $L$ acts on the fibre as the scalar $-M^6$, while the first-order Ore
action from the meridian shift $M\mapsto t^2M$ (at $t=-1+z$) contributes a
scalar derivative term: for every $f\in\mathbb Q(M)$ and every $v$ in the
fibre, $N(fv)-fN(v)$ is a $\mathbb Q(M)$-scalar multiple of $v$ (proportional
to $f'(M)\,v$). Since $N$ is additive, a $\mathbb Q(M)$-subspace of the fibre
is therefore $N$-stable as soon as $N$ maps a $\mathbb Q(M)$-basis into it.
Let $y$ denote the Riley trace variable generating the two-bridge skein basis
$\{1,y,y^2,\dots\}$, and write $y_Y$ for the projection of $y$ to the cubic
$L+M^6$ fibre, so that $\{1_Y,y_Y,y_Y^2\}$ is a $\mathbb Q(M)$-basis of that
fibre. The
exact first-order calculation on this cubic fibre shows over $\mathbb Q(M)$
that both $N(1_Y)$ and $N(y_Y)$ have vanishing $y^2$-coefficient, so the
$\mathbb Q(M)$-span of $\{1_Y,y_Y\}$ is $N$-stable and bounds the closure
dimension above by~$2$ (independently, under the lattice hypotheses of
Theorem~\ref{thm:d1} and Acu\~na's $m=2$, the lower bound
$\dim_{F_Y}\langle 1_Y\rangle_N\le m=2$ already gives this upper bound).
Moreover, the Riley-linear ($y$) coefficient of $N(1_Y)$ is nonzero over
$\mathbb Q(M)$, so $1_Y$ and $N(1_Y)$ are linearly independent and span the
same two-dimensional subspace; hence the first-order closure of $1_Y$ has exact
dimension~$2$, matching $m=2$ in Conjecture~D1. Acu\~na's torus convention is
$ML=t_A^2LM$, so $t_A=q^{-1}$ in our convention. In the standalone public
verification export, \texttt{quantum\_8\_11} and \texttt{riley\_scan} replay
the order-$13$ exponent-$2$ and Riley calculations and
\texttt{quantum\_8\_11/certify} provides the finite-field certificate together
with a conditional integer-lift first-jet check, whereas the unconditional
characteristic-zero $784$-entry marked-diagram transfer replay
(\texttt{marked\_walks}) resides in the source repository.

\subsection{Multiplicity-rule refutations}\label{subsec:refutations}
{\unformalized\par}

Characteristic-zero computational certificates give $4\le m\le5$ for the
repeated factor $LM^6+1$ on both $b(75,29)$ and $b(75,59)$, in the inverse
Schubert longitude convention. In each example, $LM^6+1$ is linear in $L$ and
is the unique boundary factor with classical upper multiplicity above~$1$
(every other factor has $d=1$), while the reduced longitude degree (including
$L-1$) is $34$; the sandwich and degree preservation therefore give quantum
order $34+(m-1)$ with $1\le m\le 5$. For $b(75,29)$ the component degrees over
$LM^6+1$ are $[1,4]$, so the total degree is $d=5$ and the component count is
$c=2$; the bound $m\ge4$ refutes $m=\max(1,d-c)=3$. For $b(75,59)$ the degree
list is $[5]$, and $m\ge4$ refutes $m=\lceil d/2\rceil=3$.
In both cases, bounded skein transfers (whose meridian-degree bound pins the
true action uniquely at the tested specialization) produce nonzero finite-field
Krylov minors of order $37$ modulo $65537$, witnessing characteristic-zero
nonvanishing of those order-$37$ minors and hence $m\ge 37-34+1=4$, while the
ambient skein rank $(75+1)/2=38$ (equivalently $d=5$) gives the upper
endpoint. The standalone public verification export ships the four Python
suites \texttt{quantum\_8\_11}, \texttt{quantum\_8\_11/certify} (finite-field
certificate and conditional integer-lift first-jet check),
\texttt{peripheral\_certify} (the $b(75,29)$ and $b(75,59)$ certificates
above), and \texttt{riley\_scan}; the characteristic-zero $784$-entry
\texttt{marked\_walks} replay and the unlocalized \texttt{trefoil\_tor} and
\texttt{tor\_support} replays summarized in Table~\ref{tab:ajforms} reside in
the source repository, as indexed in the accompanying ledger.

\appendix
\section{Certification and input ledgers}\label{app:ledgers}

\begin{center}
\begin{minipage}{\linewidth}
\renewcommand{\thetable}{A}
\refstepcounter{table}\label{tab:lean}
\centering
\footnotesize
\renewcommand{\arraystretch}{0.94}
\textbf{Table A.} Tier A declarations and public lock hashes.\par\smallskip
\begin{tabular}{@{}lll@{}}
\toprule
Theorem & Module and declaration & Public lock hash \\
\midrule
\ref{thm:qt} & \lean{Lib.Common.QuantumTorus} & \lean{spec d3f10fee1c2d}\\
 & \lean{L\_mul\_Linv}, \lean{Linv\_mul\_L} & \lean{lib f00deae2b63e}\\
 & \lean{M\_mul\_Minv}, \lean{Minv\_mul\_M} & \lean{olean 9a4b3f10af3d}\\
 & \lean{L\_mul\_M}, \lean{Linv\_mul\_M}, \lean{L\_mul\_Minv} &\\
 & \lean{L\_pow\_mul\_M\_pow}, \lean{algebraMap\_injective} &\\
\addlinespace
\ref{thm:basis}--\ref{thm:prime} & \lean{Lib.SL2.StepZero} & \lean{spec 34cab29ead89}\\
\ref{thm:basis} & \lean{meridian\_basis}, \lean{mem\_fixedMeridian\_iff} & \lean{lib 48b638709275}\\
 & \lean{invariantBasis} & \lean{olean c76fe7dd25c8}\\
\ref{thm:stepzero} & \lean{stepZero} &\\
\ref{thm:stepone} & \lean{stepOne}, \lean{stepOne\_baseChange} &\\
\ref{thm:prime} & \lean{classicalLocalization} &\\
\addlinespace
\ref{thm:dvr} & \lean{Lib.SL2.DVRLattice} & \lean{spec 112757f792f2}\\
 & \lean{charpoly\_eq\_of\_intertwiner} & \lean{lib 1ba332d22201}\\
 & & \lean{olean 593b321f3235}\\
\addlinespace
\ref{thm:u}, \ref{thm:rec}--\ref{thm:reduced} & \lean{Lib.SL2.TheoremU} & \lean{spec 9893147825b3}\\
\ref{thm:u} & \lean{theoremU} & \lean{lib ff1fc0d32747}\\
\ref{thm:rec} & \lean{recurrence\_dvd\_charpoly} & \lean{olean 6fe232904aa1}\\
\ref{thm:class} & \lean{classical\_charpoly\_eq} &\\
 & \lean{classical\_minpoly\_dvd} &\\
\ref{thm:reduced} & \lean{reduced\_charpoly} &\\
\addlinespace
\ref{thm:rad} & \lean{Lib.SL2.RadicalD1} & \lean{spec 5911a6f908aa}\\
 & \lean{tor\_cokernel}, \lean{radical\_aj} & \lean{lib 44ef5b85406d}\\
 & & \lean{olean e80fc0669306}\\
\addlinespace
\ref{thm:divide}--\ref{thm:smith}, \ref{thm:d1} & \lean{Lib.SL2.D1Core} & \lean{spec 48e6fb0c7d8e}\\
\ref{thm:divide} & \lean{dividedOperator}, \lean{operator\_lift\_change} & \lean{lib c53bba3a17d9}\\
\ref{thm:smith} & \lean{mem\_orderIdeal\_iff} & \lean{olean b7326fc96f60}\\
 & \lean{torsionLayer\_equiv}, \lean{smith\_tails} &\\
\ref{thm:d1} & \lean{curve\_invariant}, \lean{d1Core} &\\
\addlinespace
\ref{thm:dk}, \ref{thm:idealcrit}, & \lean{Lib.SL2.DerivedKernel} & \lean{spec eb24873041df}\\
\ref{thm:factorwise}--\ref{thm:qrel} & & \lean{lib 3e9e7a2a51c3}\\
\ref{thm:dk} & \lean{specialized\_le}, \lean{kernel\_sequence} & \lean{olean 7855768ba01d}\\
 & \lean{short\_exact}, \lean{kernel\_criteria} &\\
\ref{thm:idealcrit} & \lean{ideal\_criteria} &\\
\ref{thm:factorwise} & \lean{reduced\_minpoly\_squarefree} &\\
 & \lean{factorwise\_of\_sandwich}, \lean{theoremU\_factorwise} &\\
\ref{thm:resbridge} & \lean{minpoly\_eq\_of\_factorwise} &\\
 & \lean{residue\_kernel}, \lean{exists\_toResidueLaurent\_lift} &\\
\ref{thm:qrel} & \lean{noFiniteDimensionalModules\_of\_quantum\_relation} &\\
\addlinespace
\ref{thm:iface-unloc}--\ref{thm:iface-loc} & \lean{Lib.SL2.ExternalTopologyInterface} & \lean{spec ac9b3820068e}\\
\ref{thm:iface-unloc} & \lean{kernel\_sequence}, \lean{kernel\_short\_exact} & \lean{lib a0ef0ffe3a46}\\
 & \lean{kernel\_criteria}, \lean{radical\_composition\_factors} & \lean{olean 48beadc7ef4b}\\
 & \lean{radical\_aj}, \lean{symmetric\_radical} &\\
 & \lean{specialized\_eq\_radical\_iff\_surjective} &\\
\ref{thm:iface-loc} & \lean{localized\_upper}, \lean{localized\_factorwise} &\\
 & \lean{localized\_classical}, \lean{localized\_recurrence} &\\
 & \lean{first\_order}, \lean{smith\_tails} &\\
\bottomrule
\end{tabular}
\par\smallskip
Replace a module prefix \texttt{Lib.} with \texttt{HQMath.} and append
the declaration suffix for the full Lean name. Public-edition SHA-256
prefixes (\lean{spec}, \lean{lib}, \lean{olean}) were verified under clean-room
Linux Colab replay across two runs (\lean{v1} Targets~1--6 and resumed
\lean{v3} Targets~7--8 with full upstream \lean{Lib} kernel replay); the public
standalone Lean~4.36.0 packages are published at
\url{https://github.com/EnDev13/aj-cokernel-torsion-lean}.
\end{minipage}
\end{center}

\bigskip
\begin{center}
\begin{minipage}{\linewidth}
\renewcommand{\thetable}{B}
\refstepcounter{table}\label{tab:topology}
\centering
\footnotesize
\renewcommand{\arraystretch}{0.94}
\textbf{Table B.} Literature inputs and proposed matches (all rows are Tier~B:
\extinput{} for unformalized topology theorems and \litmatch{} for the cited
source correspondence).\par\smallskip
\begin{tabular}{@{}p{.25\textwidth}p{.71\textwidth}@{}}
\toprule
\raggedright Proposed topology input & \raggedright Published source and remaining match\tabularnewline
\midrule
\raggedright Boundary algebra and specialization &
\raggedright
Frohman--Gelca \cite[Thm.~2]{fg} identifies the torus skein algebra
with the inversion invariants. The specialization kernel uses base
change.\tabularnewline
\addlinespace[2pt]
\raggedright Classical exterior algebra and peripheral map &
\raggedright
Bullock and Przytycki--Sikora (via Gunningham--Jordan--Safronov
\cite[\S5.3]{gjs}) give the classical specialization; L\^e \cite[Cor.~5.8]{le}
identifies the two-bridge coordinate ring, and L\^e--Tran \cite[Lem.~3.2]{letran}
gives the localized square. The unlocalized square requires the corresponding
compatibility.\tabularnewline
\addlinespace[2pt]
\raggedright Lattice finiteness and torsion-freeness &
\raggedright
L\^e \cite[Thm.~2, \S\S5.2, 6.1]{le} gives freeness over the meridian
polynomial ring for two-bridge exteriors, with localized base change in
L\^e--Tran \cite[\S3]{letran}. Match the meridian action and coefficient
extension.\tabularnewline
\addlinespace[2pt]
\raggedright Reduced fibre and boundary polynomial &
\raggedright
L\^e \cite[Cor.~5.8]{le}, L\^e--Tran
\cite[Prop.~2.2, Cor.~2.3, Prop.~2.4, Lem.~3.2]{letran} and Boden--Curtis
\cite[\S3.1]{bc}. Match longitude and marked vector, identify the minimal
polynomial with the irreducible longitude factors of $A$ surviving in
$\mathbb C(M)[L^{\pm1}]$, and match the characteristic-polynomial exponents
with the Boyer--Zhang degrees (including descent and the abelian factor).\tabularnewline
\addlinespace[2pt]
\raggedright Generic module vanishing and finite classical cokernel &
\raggedright
Frohman--Gelca \cite[Thm.~2]{fg} supplies the torus identification;
Theorem~\ref{thm:qrel} formalizes the determinant obstruction for $LM=qML$,
while generic base change and transfer to the inversion-invariant subalgebra
remain unformalized (\unformalized). For \lean{finiteClassicalCokernel\_D} on
hyperbolic two-bridge knots with rationally irreducible Riley polynomial,
L\^e--Zhang \cite[Thm.~1.6(1), Rem.~2.5, Prop.~4.1(2), \S5]{lz} (with the
argument before Cor.~1.8; Prop.~2.7 for the nonabelian boundary polynomial)
gives surjectivity over the meridian trace field, and L\^e \cite[Thm.~2]{le}
gives finiteness over the meridian polynomial ring, making the unlocalized
cokernel finite-dimensional over $k$; general knots need a separate argument.\tabularnewline
\addlinespace[2pt]
\raggedright Generic evaluation kernel and normalization &
\raggedright
L\^e \cite[\S4, Lem.~4.4, Prop.~6.1]{le} uses flat extension and a principal
left ideal in the generic skew Laurent ring. Match that flatness and Ore
argument to \lean{GenericKernel}, and check the nonzero constant term and
nonzero reduction.\tabularnewline
\addlinespace[2pt]
\raggedright Coefficients and recurrence &
\raggedright
L\^e--Tran \cite[\S3, Lem.~3.2]{letran} gives the localized coefficient setup
(algebraic base change in \lean{StepZero.\allowbreak classicalLocalization},
\lean{TheoremU.\allowbreak transported\_coeff\_smul}). For L\^e's cleared
identity \cite[Lem.~4.4]{le}, check nonzero reduction of $g$;
\lean{localized\_recurrence} yields only an upper bound for $\widehat A$
(obtaining a lower bound requires a separate argument, such as the sufficient
equality $\widehat P=\widehat A$).\tabularnewline
\addlinespace[2pt]
\raggedright First-order inputs &
\raggedright
L\^e--Tran \cite[Prop.~2.2, Cor.~2.3, Lem.~3.2]{letran} supplies classical
comparisons. Given the reduced classical comparison and normalized
factorization of $\bar\beta$, \lean{first\_order} (via
Theorems~\ref{thm:factorwise}, \ref{thm:resbridge}) derives $h_Q$,
$h_{\rm point}$ and $Q_{\rm lift}$ algebraically (Tier~A); matching the knot's
classical fibre and factors remains external.\tabularnewline
\addlinespace[2pt]
\raggedright Symmetric recurrence-ideal inclusions &
\raggedright
L\^e \cite[Prop.~4.3]{le} gives \lean{peripheral\_le} before localization
(\cite[Lem.~4.4]{le} gives the cleared identity for \cite[Cor.~3.6]{letran}).
For \lean{sikoraInclusion}, Sikora \cite[Conj.~9]{sikora} is conjectural in
general (proved for torus knots via Tran \cite[Thm.~1, Lem.~2.5, \S2.3]{tran})
and is entered strictly as a conditional input.\tabularnewline
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\end{document}